\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{newpxtext}
\usepackage[english]{babel}
\usepackage[margin=27mm,headheight=15pt,headsep=16pt,footskip=29pt]{geometry}
\usepackage{amsmath,amsthm,mathtools,newpxmath,microtype,enumitem,booktabs,array,tikz-cd}
\usepackage{xcolor}
\usepackage{fancyhdr,xurl}
\usepackage[colorlinks=true,allcolors=teal!70!black,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Ternary cubics over subrings and radical extensions},pdfauthor={Taoyu Zhu}}
\usepackage[font=small,labelfont=bf]{caption}
\definecolor{ink}{HTML}{164E54}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2em,topsep=4pt,itemsep=2pt}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\newenvironment{restated}[1]{\par\medskip\noindent\textbf{Theorem~\ref{#1}.}\enspace\itshape}{\par\medskip}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}

\allowdisplaybreaks[2]
\title{\bfseries Ternary cubics over subrings and radical extensions}
\author{Taoyu Zhu$^{1,2}$\\[4pt]
\small $^{1}$ Biomedical Pioneering Innovation Center (BIOPIC), Peking University\\
\small $^{2}$ Ourproof}
\date{Research draft, 23 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We give a family of smooth cubic surfaces for which
solvability in three unknowns remains undecidable after
adjoining compatible roots of infinitely many polynomials
and inverting infinitely many linear factors.
Every solution descends to the same integer polynomial ring.
Distinct simple zeros keep the local extensions of full
degree even when several root orders are divisible by the
residue characteristic.
Two residue tests then remove the allowed poles.
The same family works over every intermediate ring
containing the integer polynomial ring.
\end{abstract}

\section*{AI Disclosure}
The author proposed the research question and supplied
prior manuscripts. OpenAI Codex developed the extension
argument, drafted the text and prepared finite examples.
The proofs await author review and
have not been formally verified or externally refereed.

\tableofcontents
\clearpage
\section{Introduction}

Let \(t\) be an indeterminate. What happens to a Diophantine
representation over \(\Z[t]\) when we allow arbitrarily
large denominators and roots of unbounded order?
For one family of cubics we can make both changes while
keeping every solution. The construction uses a computably
enumerable complete set \(K_0\subseteq\mathbb N\), with
\(0\in\mathbb N\).

Let \(L\) be a field of characteristic zero. Suppose it has
discrete valuations with uniformizers \(5\) and \(13\), respectively.
Let \(\mathcal P\) be any set of odd rational primes \(p\)
for which \(L\) has a discrete valuation with uniformizer
\(p\) and residue field in which \(-1\) is not a square.
In particular \(p\equiv3\bmod4\). For \(t\) transcendental
over \(L\) and \(a=17/65\) put
\begin{equation*}
 A(L,\mathcal P)=L\left[
 t^{1/n},\ (1-at)^{1/m},\ (t-p)^{-1}:
       n,m\ge1,\ p\in\mathcal P\right].
\end{equation*}
Choose compatible roots of each of the first two elements
in an algebraic closure of \(L(t)\). Thus the root of order
\(dn\) raised to \(d\) is the root of order \(n\). We do
not adjoin other branches of the same root. The finite
presentations below also define the ring as a direct limit.

\begin{restated}{th:radical45}
For every \(L,\mathcal P\) as above and every unital subring
\(\Z[t]\subseteq R\subseteq A(L,\mathcal P)\), the same
\(H\in\Z[T,e,X,Y,Z]\) of total degree three in \(e,X,Y,Z\)
satisfies, for \(e\in\mathbb N\),
\[
 \{(X,Y,Z)\in R^3:H(t,e,X,Y,Z)=0\}
 =
 \{(X,Y,Z)\in\Z[t]^3:H(t,e,X,Y,Z)=0\}.
\]
This set is empty for \(e\notin K_0\) and Zariski dense
on the surface for \(e\in K_0\). The projective closures
are smooth over \(\Q(t)\), and the affine surfaces are
isomorphic over \(\Q(t)\).
\end{restated}

For \(L=\Q\) all primes \(p\equiv3\bmod4\) can be used.
We can also keep both radical towers and allow infinitely
many more, with a suitable infinite set of primes for the
poles. For example, write \(h_i=\Phi_{5^i}/(r_i s_i)\)
where \(\Phi\) is the cyclotomic polynomial. Use
\(r_i,s_i,\mathcal P,M_i,A\) as specified in
Section~\ref{sec:many46}. The ring \(A\) allows roots of
\(t\) of all orders, roots of \(h_i(t)\) of orders in
\(M_i\), and poles at the primes of \(\mathcal P\).

\begin{restated}{th:many46}
For every choice in~\eqref{eq:many46} and every unital ring
\(\Z[t]\subseteq R\subseteq A\), the fixed polynomial
\(H\) of Theorem~\ref{th:radical45} satisfies
\[
 \{(X,Y,Z)\in R^3:H(t,e,X,Y,Z)=0\}
 =
 \{(X,Y,Z)\in\Z[t]^3:H(t,e,X,Y,Z)=0\}
\]
for all \(e\in\mathbb N\). In particular the projective
closures are smooth and the affine solution sets are empty
for \(e\notin K_0\) and Zariski dense for \(e\in K_0\).
One can take all \(M_i=\mathbb N_{>0}\) and an infinite
computable \(\mathcal P\), or take all odd orders at every
\(h_i\) and every prime \(3\bmod4\) as a pole.
Both choices admit computable presentations of \(A\).
\end{restated}

Corollary~\ref{cor:both46} includes the original linear
radical for a specific choice of these primes.
In the two-tower case the numbers \(1-17/65=48/65\) and \(1-68/65=-3/65\)
differ by a factor of \(-16\). At \(p=7\) the first is
\(3\) and the second is \(2\) modulo seven. The second
is a square, so we work above \(t=4\). At \(p=3\)
both values vanish. Example~\ref{ex:radical45} treats
this collision on a curve of genus ten.

A Laurent solution may have a pole at zero, even if the
original equation has polynomial coefficients. On an affine
curve with many points at infinity this problem occurs at
each missing point. For the cubics considered here the
obstruction can be seen in two leading coefficients. Their
ratio would solve one of three quadratic equations.
We choose a different residue field to obstruct each equation.
This works, for instance, with coefficients in the Gaussian
integers, where no ordering is available.

The Davis--Putnam--Robinson--Matiyasevich theorem
\cite{DPR,Mat} supplies integer equations representing
computably enumerable sets. Denef~\cite{DenefPoly} established
undecidability for polynomial rings in characteristic zero.
Moret-Bailly and Shlapentokh~\cite{MS27} treated holomorphy
rings in characteristic zero. Koymans and Pagano
\cite[Theorems 1.1 and 1.2]{KP22} proved undecidability for
all infinite finitely generated rings and Diophantine
definability of the integers in every number ring.
Their general assertion does not impose our degree and
variable bounds. In a different direction, Sun and
Xie~\cite{SX} report a reduction with five unrestricted
integer unknowns and one with four nonnegative unknowns.
Our three unknowns take values in rings of positive
transcendence degree. Specializing the parameter to an integer
loses the degree used in the descent.

\begin{definition}
For the chosen \(K_0\), a domain \(R\), a transcendental
\(t\in R\), and \(H\in\Z[T,e,X,Y,Z]\), write \(V_e(R)\) for
the triples in \(R^3\) satisfying \(H(t,e,X,Y,Z)=0\).
Equality \(V_e(R)=V_e(\Z[t])\) means that every individual
coordinate descends, including at inputs with infinitely many
solutions.
\end{definition}

\begin{restated}{th:vertical44}
Let \(A\) be an integral domain of finite type over \(\Q\) and
\(R\subseteq A\) a unital subring containing an element
transcendental over \(\Q\). There exist a transcendental
\(t\in R\) and a polynomial \(H\in\Z[T,e,X,Y,Z]\) of total
degree three in \(e,X,Y,Z\) such that for every \(e\in\mathbb N\)
\[
 \{(X,Y,Z)\in R^3:H(t,e,X,Y,Z)=0\}
 =
 \{(X,Y,Z)\in\Z[t]^3:H(t,e,X,Y,Z)=0\}.
\]
This set is nonempty precisely for \(e\in K_0\), in which case
it is Zariski dense on the surface. Over \(\Q(t)\) every member
has smooth projective closure. The members are affinely
isomorphic over this field.
\end{restated}

The premise on \(R\) is essential to this proof. It applies to
\(\Q(i)[x,x^{-1}]\), where neither a real ordering nor a
common denominator for all candidate solutions is available.
For the additive group of all rational exponents,
Theorem~\ref{th:group44} also allows \(x^{1/n}\) and
\(x^{-1/n}\) for every \(n\), with one fixed cubic.

To illustrate the obstruction, take \(R=\Z[i][T,T^{-1}]\)
and \(t=T\). Choose weights \(1,2,6\). If the first two
coordinates tie for the highest pole order at zero, their
leading ratio will have to satisfy \(z^2+2=0\bmod5\).
The squares modulo five are \(0,1,4\), which excludes
\(z^2=3\). Figure~\ref{fig:local43} gives the three tests.
\begin{figure}[ht]
\centering
\begin{tabular}{c|rrr}
\toprule
Tied pair \(j,k\)& prime \(p\)& image of \(i\)& \(-a_k/a_j\bmod p\)\\
\midrule
\(1,2\)&5&2&3\\
\(1,3\)&13&5&7\\
\(2,3\)&17&4&14\\
\bottomrule
\end{tabular}
\caption{Each row sends \(i^2\) to \(-1\). The last column
gives a nonsquare in the indicated prime field.}
\label{fig:local43}
\end{figure}

We include the reflection and circuit arguments of
Zhu~\cite{ZC26} to identify precisely which congruences
must survive the changes in the cubic.
Section~\ref{sec:twist43} first treats finitely generated
rings by prescribing three different quadratic weights.
In Section~\ref{sec:vertical44} the same obstruction works
over fields of constants once denominators are controlled.
A simple zero and a double zero on the special fibre
supply the necessary distinction. Section~\ref{sec:group44}
compares their multiplicities when reduction makes a
monomial substitution inseparable.
Section~\ref{sec:radical45} replaces those two multiplicities
by a choice between two points on the normalization. The
chosen point survives when the largest remaining denominator
prime is used for reduction.

\section{Reading an integer circuit in two coefficients}
\subsection{Two coefficients in a product of reflections}

Use independent variables \(A,B,C\). Let \(S_i\) be the
three matrices changing only the indicated coordinate of
a column \((u,v,w)^{\mathsf t}\), by the rules
\[
  S_1:\ u\mapsto -u+Cv+Bw,\quad
  S_2:\ v\mapsto -v+Cu+Aw,\quad
  S_3:\ w\mapsto -w+Bu+Av .
\]
Each is an involution. Write \(I\) for the identity,
\(\mathfrak m=(A,B,C)\), and \(D_j\) for the degree-\(j\)
homogeneous part of an entry of a matrix. For a word \(W\)
we use the same letter for its matrix, with the rightmost
letter acting first.

\begin{lemma}\label{lem:reflection24}
Fix \(d\ge1\), put \(k=2d+2\) and \(L=2^{2k+1}\).
For every word \(W\) there are integral homogeneous forms
\(p,q\) in three variables, of degrees \(d,d+1\), such that
\begin{equation}\label{eq:readmat24}
 \begin{aligned}
 D_k(W_{13})&=AC\,p(A^2,B^2,C^2),\\
 D_{k+1}(W_{23})&=A\,q(A^2,B^2,C^2).
 \end{aligned}
\end{equation}
Conversely, if all coefficients of \(p,q\) are divisible
by \(L\) and \(q(1,0,0)=0\), some word satisfies
\eqref{eq:readmat24} and
\[
                 W\equiv I\bmod\mathfrak m^k,\qquad
                 D_k(W_{23})=0 .
\]
\end{lemma}
\begin{proof}
Conjugating by a diagonal sign matrix with signs
\(\epsilon_1,\epsilon_2,\epsilon_3\) replaces
\(A,B,C\) by
\(\epsilon_2\epsilon_3 A,\epsilon_1\epsilon_3 B,
\epsilon_1\epsilon_2 C\). Thus the exponent parities
in entry \(13\) are \(010\) or \(101\), and in entry
\(23\) they are \(100\) or \(011\). The specified
degrees give the first assertion.

Write \(J_1,J_2,J_3\) for the standard infinitesimal
rotations in the planes \(23,31,12\), respectively.
The words
\[
       (S_2 S_3)^2,\qquad (S_3 S_1)^2,\qquad (S_1 S_2)^2
\]
are the identity to order zero. Their linear terms are,
up to sign, \(2AJ_1,2BJ_2,2CJ_3\), by matrix
multiplication. If two words start with \(I+U_i\)
and \(I+V_j\) in positive degrees \(i,j\), their group
commutator starts with \(I+U_iV_j-V_jU_i\) through
degree \(i+j\). This follows by multiplying their
difference in opposite orders by the two inverses.
For distinct indices the bracket of two rotations is
up to sign the remaining rotation.

Assign the three letters \(A,B,C\) the three nonzero
labels of \(\F_2^2\), in order. Any monomial of degree
\(l\ge2\) involving at least two letters and with nonzero
sum of labels gives a word with initial nonconstant term
\[
           \pm2^l A^a B^b C^c J_i,\qquad a+b+c=l ,
\]
where \(i\) labels the sum. Indeed peel off a letter
whose label differs from the total and bracket it with
the remaining word. If the remainder would be a pure
power of length at least two, the original multiset is
one letter and several copies of a second. The second
letter must occur an odd number of times, since the
removed letter differs from the sum. Remove one copy
of the second letter instead. The remainder is then mixed
with nonzero sum. This proves the assertion by induction,
starting with two different letters. Such mixed commutator
words also become the identity on each coordinate axis,
since any first-order generator whose letter vanishes
becomes the identity there.

Each monomial in the first line of~\eqref{eq:readmat24}
is mixed and has the label of \(B\). The corresponding
word, or its inverse, contributes the desired monomial
times \(2^k\) to entry \(13\) and zero to entry \(23\)
in degree \(k\). Multiply powers of these words to produce
the first line. The exponents can all be taken divisible
by \(2^{k+1}\). Since \(2k>k+1\), the resulting error
in entry \(23\) in degree \(k+1\) has coefficients
divisible by \(2^{k+1}\). It vanishes on the \(A\)-axis.
Every required correction in the second line is therefore
a sum of mixed monomials with the label of \(A\), with
the same divisibility. Words of order \(k+1\) correct
it without changing any term of order \(k\).
\end{proof}

\subsection{Reading an integer circuit by evaluations}

We use homogeneous coordinates \((u,v,w)\) and take
representatives with \(w=1\). A test at a rational point
\(P\) will have one of the forms
\begin{equation}\label{eq:tests24}
 \begin{aligned}
    &a p(P)+b q(P)+c(e)=0,\\
    &p(P)^2+a p(P)+b q(P)+c(e)=0,
 \end{aligned}
\end{equation}
where \(a,b\) are rational and \(c\) is rational affine.
Each point will have \(u\ne0\). Repetition of a point
in the list of tests would be harmless.

\begin{lemma}\label{lem:lines24}
One can choose \(d\) and finitely many tests
\eqref{eq:tests24} with the following properties.
\begin{enumerate}
\item If integral forms \(p,q\) of degrees \(d,d+1\)
pass the tests, then \(e\in K_0\).
\item If \(e\in K_0\), there are such forms meeting the
additional divisibility and vanishing requirements of
Lemma~\ref{lem:reflection24}.
\end{enumerate}
\end{lemma}
\begin{proof}
By Davis--Putnam--Robinson--Matiyasevich~\cite{DPR,Mat}
start with an integer circuit for \(K_0\). Use four
squares for nonnegativity if necessary. Use pins to
constants or the input, equality, addition and squaring.
To implement a product use \(2xy=(x+y)^2-x^2-y^2\).
Use fresh copies to make the wires within each operation
distinct and give each pin a separate wire, using
equality to identify copies. Append a chain of \(s\) squarings to each
original scalar, with no additional restriction on the
last output. These wires do not themselves start chains.
The total number of wires and operations is \(O(s+1)\).
Choose \(d=O(s+1)\) large enough for \(d+1\) wire lines
and \(d\) operation lines, allowing unused lines.

Use the lines
\[
       L_i=v-iu-i^2 w,\quad 1\le i\le 2d+1,\qquad
       P_{ij}=(-(i+j),-ij,1).
\]
The intersections are \(P_{ij}\) for \(i\ne j\), since
\(L_h(P_{ij})=-(h-i)(h-j)\). There are no triple
intersections. Put \(I=\{1,\ldots,d+1\}\),
\(J=\{d+2,\ldots,2d+1\}\). Require \(p\) to vanish at
every intersection within \(I\). Its restriction to
each wire line is a multiple of the product of the
other wire lines, by the \(d\) distinct zeros there.
Subtracting the resulting multiples leaves a form of
degree \(d\) divisible by \(d+1\) distinct linear forms.
Hence
\[
              p=\sum_{i\in I} r_i H_i,\qquad
              H_i=\prod_{h\in I\setminus\{i\}}L_h .
\]
For \(q\), first impose vanishing at \(d+2\) distinct
points \((a,0,1)\) with \(a>0\), then at the intersections
within \(J\). Thus \(v\mid q\), and there are linear
forms \(l_j\) with
\[
              q=v\sum_{j\in J} l_j G_j,\qquad
              G_j=\prod_{h\in J\setminus\{j\}}L_h .
\]
Indeed on line \(j\) the quotient \(q/v\) has degree \(d\)
and \(d-1\) known zeros. Divide there by \(G_j\),
extend the resulting linear form, and subtract all such
terms. A remaining multiple of \(\prod_{j\in J} L_j\)
can be absorbed into one \(l_j\). We may choose each
restriction \(l_j\) independently.

Fix a positive integer \(B_*\) to be specified below.
At \(P_{ij}\) with \(i\in I,\ j\in J\) the quantities
\[
       x_i=\frac{p(P_{ij})}{B_*H_i(P_{ij})},
       \qquad
       y_{ij}=\frac{q(P_{ij})}{B_* v(P_{ij})G_j(P_{ij})}
\]
read \(r_i/B_*\) and \(l_j(P_{ij})/B_*\) respectively.
Here \(v(P_{ij})=-ij\). On the operation line \(j\) the
second values are an affine function of the index \(i\).

For a three-wire operation choose the three corresponding
indices \(i_1,i_2,i_3\); for a two-wire operation use a
third, distinct index with a zero term. A required identity
has the form \(\sum_{t=1}^3 f_t(x_{i_t})=0\), with
each \(f_t\) zero, signed linear or a signed square.
Put
\[
    (\lambda_1,\lambda_2,\lambda_3)=
          (i_2-i_3,i_3-i_1,i_1-i_2).
\]
At the three crossings require
\(\lambda_t y_{i_tj}= f_t(x_{i_t})\).
These are tests of~\eqref{eq:tests24} after normalizing
any nonzero quadratic coefficient. The three values are
affine in the indices exactly when the required identity
holds, since \(\sum\lambda_t=\sum\lambda_t i_t=0\).
An extra wire may be reserved for the zero term.
A pin on wire \(i\) is a single linear test of \(p\)
at \(P_{i,2d+2}\), with the same formula for \(x_i\).
The auxiliary lines used only for evaluation impose no
other conditions.

For integral wire values the specified affine function
on a line has coefficients with denominators dividing
\(D=((2d+2)!)^2\), by interpolation at two indices.
The argument \(i\) is \(-u-j\) in the affine chart, so
the same bound holds for a homogeneous linear extension.
Take \(B_*=LD\) with \(L\) as in Lemma~\ref{lem:reflection24}.
Choosing \(r_i=B_*x_i\) and taking \(l_j\) to be \(B_*\)
times the homogeneous extension of the interpolated function
makes every coefficient of both forms divisible by \(L\),
and \(q(1,0,0)=0\). Unused entries can be zero.

Conversely, for integral \(p\) every wire has denominator
at most \(B_*(2d+2)^{2d}\), by evaluation at
\(P_{i,2d+2}\) even when no pin is used.
The logarithm of this bound is \(O((s+1)\log(s+2))\).
Choose \(s\) by search until \(2^{2^s}>B_*(2d+2)^{2d}\).
A reduced denominator greater than one on an original
wire would violate the bound at the end of its chain.
The recovered circuit therefore solves the original
integer problem.
\end{proof}

\section[Three unknowns over finite type domains]{Three unknowns over finitely generated domains of positive transcendence degree}
\label{sec:twist43}

\begin{theorem}\label{th:twist43}
Let \(R\) be a domain finitely generated as a ring, of characteristic
zero and of positive transcendence degree over \(\Q\).
There are a transcendental element \(t\in R\) and a polynomial
\(H\in\Z[T,e,X,Y,Z]\) with the following properties.
For every \(e\in\mathbb N\), the cubic \(H(t,e,X,Y,Z)=0\)
has smooth projective closure over \(\Q(t)\).
Its set of solutions in \(R^3\) is exactly its set of solutions
in \(\Z[t]^3\). This set is empty for \(e\notin K_0\) and
Zariski dense on the surface for \(e\in K_0\).
The degree in \(X,Y,Z\) is three, and even the total degree
in \(e,X,Y,Z\) is three.
\end{theorem}

Thus a single named coefficient \(t\), together with the integers,
suffices for undecidability in this family. Both \(t\) and \(H\)
may depend on the ring. The assertion is for each fixed ring.
No algorithm for recognizing finite presentations of such rings
is required. In particular, the hypotheses exclude number rings
and fields containing \(\Q\).

The difficulty is that a function with several possible poles
need not have nonnegative pole order at any chosen one of them.
We first exclude all but one pole. At a competing pole a Vieta
involution reduces the largest pole order unless two orders tie.
Three independent residue tests rule out the three possible ties.
The tests apply even to a ring containing a square root of \(-1\).

\subsection{Coefficients at finitely many places}

\begin{lemma}\label{lem:res43}
Let \(L\) be a field finitely generated over \(\Q\).
Every finite subset of \(L\) is contained in a normal finitely
generated \(\Z\)-subalgebra \(B\) of \(L\) which admits maps
to \(\F_p\) for infinitely many rational primes \(p\).
\end{lemma}
\begin{proof}
Take a transcendence basis \(\boldsymbol x\) and a primitive
element \(z\) over \(\Q(\boldsymbol x)\). Over
\(B_0=\Z[\boldsymbol x,1/h]\), for a suitable nonzero polynomial
\(h\), the minimal polynomial of \(z\) is monic with unit
discriminant and the prescribed elements belong to \(B=B_0[z]\).
This ring is integrally closed. Indeed the trace pairing in the
power basis is unimodular, and an element integral over \(B\)
pairs into \(B_0\) with each basis element by integrality and
normality of \(B_0\).
Specialize \(\boldsymbol x\) at integers off \(h=0\). Infinitely
many primes away from the denominators give a root of the
specialized polynomial modulo \(p\). To see this, clear
denominators to get a nonconstant integral polynomial \(g\).
If only primes dividing \(M\) occurred in its nonzero values,
choose \(b\) with \(g(b)\ne0\). Then
\(g(b+Mg(b)n)/g(b)\) is an integer congruent to \(1\bmod M\)
and has unbounded absolute value, a contradiction.
These roots give the claimed maps.
\end{proof}

\begin{lemma}\label{lem:boundary43}
There are a field \(E\) finitely generated over \(\Q\), a
smooth projective integral curve \(C/E\) with function field
\(\operatorname{Frac}R\), a finite nonempty set \(\Delta\)
of closed points, \(Q\in\Delta\), and \(t\in R\) such that
\begin{enumerate}
\item all elements of \(R\) are regular outside \(\Delta\),
\item \(t\) has a pole at \(Q\) and vanishes at every point
of \(\Delta\setminus\{Q\}\),
\item at all these latter points \(P\) one can choose parameters
\(x_P\) and embeddings into Laurent series fields such that
\(R\subset B((x_P))\), with the same \(B\) as in
Lemma~\ref{lem:res43} for all \(P\).
\end{enumerate}
\end{lemma}
\begin{proof}
Take a transcendence basis from \(R\) and let \(E\) be
generated over \(\Q\) by all but its last member.
The normalization of \(E[R]\) is finite over it and is the
coordinate ring \(A\) of an open subset of the smooth projective
model \(C/E\). Its complement \(\Delta\) is finite and nonempty.
Take \(Q\in\Delta\) and \(0\ne c\in E[R]\) with \(cA\subset E[R]\),
obtained by clearing the denominators of module generators.
Choose an effective divisor \(D\) supported on the other boundary
points with coefficients greater than their pole orders of \(c\).
By Riemann--Roch~\cite{RR27}, for large \(n\) there is a nonzero
function \(b\) in \(\mathcal L(nQ-D)\) with pole order at \(Q\)
greater than \(\operatorname{ord}_Q c\), since the dimensions
are unbounded. Then \(cb\in E[R]\). Clear its coefficient
denominators by a nonzero integral polynomial in the selected
basis elements of \(E\). It is a constant on \(C\), so the
result \(t\in R\) has the asserted zeros and pole.

At \(P\ne Q\) in \(\Delta\), a local uniformizer \(x=x_P\)
identifies the completion with \(\kappa(P)((x))\).
Indeed \(\kappa(P)/E\) is finite separable, so a primitive
element lifts by Hensel's lemma to give a coefficient field.
Each of a finite set of ring generators is algebraic over \(E(x)\).
After multiplying by a power of \(x\), its expansion is a series
\(y\) satisfying \(J(x,y)=0\) for a polynomial over \(E\) with
\(J_y(x,y)\ne0\). Write \(l=\operatorname{ord}_x J_y(x,y)\).
For \(n>l\) truncate to \(y_0\) below degree \(n\).
Then
\[
 x^{-n-l}J(x,y_0+x^n V)
\]
is a polynomial in \(x,V\) specializing at \(x=0\) to a linear
polynomial with nonzero slope. This follows by Taylor expansion,
using \(J(x,y)=0\) for the constant term. Recursive solution now
uses only the coefficients of this polynomial and the inverse
slope, in addition to the initial truncation. Embed the finitely
many residue fields in a common finite extension of \(E\).
Lemma~\ref{lem:res43} applied to all this finite data gives \(B\).
Sums and products of Laurent series preserve the asserted
coefficient condition. If there are no other boundary points,
one can take \(B=\Z\).
\end{proof}

\subsection{Ruling out a tie in the pole orders}

Choose three distinct odd primes \(p_{ij}\), \(1\le i<j\le3\),
and maps \(B\to\F_{p_{ij}}\) as above. Choose positive integers
\(a_1,a_2,a_3\), units modulo all three primes, such that
\[
             -a_j/a_i\text{ is a nonsquare modulo }p_{ij}.
\]
At each prime one may prescribe \(a_i=1\), \(a_j\) equal
to the negative of a nonsquare, and the remaining weight
equal to \(1\), then use the Chinese remainder theorem.
Write \(B'=B[1/(a_1a_2a_3)]\). It is still normal and the
three maps extend.

\begin{lemma}\label{lem:poles43}
Let \(x\) be a series variable. Suppose \(K,\ell_i,d_0\in B'[[x]]\),
\(K(0)\ne0\), and \(K(0)\) maps to zero at all three primes.
Every solution in \(B'((x))^3\) of
\[
       \sum_{i=1}^3 a_i U_i^2-KU_1U_2U_3-\sum_{i=1}^3\ell_iU_i=d_0
\]
belongs to \(B'[[x]]^3\).
\end{lemma}
\begin{proof}
Order the pole orders \(r\ge q\ge h\), allowing negative
values and assigning \(-\infty\) to a zero coordinate.
Suppose \(r>0\). If \(r=q\), say in coordinates \(i,j\),
then \(h>0\) would make the triple product strictly dominant.
For \(h\le0\) let \(b\in B'\) be the constant term of the
remaining coordinate. The ratio \(z\) of the two leading
coefficients satisfies
\[
                  a_i z^2-K(0)b z+a_j=0 .
\]
It belongs to \(\operatorname{Frac}B'\) and is integral over
\(B'\), hence belongs to \(B'\). Reduction at \(p_{ij}\)
contradicts the choice of weights. No division of leading
coefficients in the residue field is needed.

If \(r>q\), the only possible balance is \(2r=r+q+h\).
In particular \(q,h>0\). Replace the coordinate of order \(r\) by
\[
     U'_i=(K U_jU_k+\ell_i)/a_i-U_i ,
      \qquad \{i,j,k\}=\{1,2,3\}.
\]
By the quadratic equation \(a_iU_iU'_i\) has pole order at
most \(2q<2r\). The maximum strictly drops. Repeating gives
a regular triple in finitely many steps. Each involution preserves
regular triples, so reversing the steps proves regularity of the
original triple.
\end{proof}

\subsection{Encoding the tests on a weighted cubic}

Use the forms and tests of Lemmas~\ref{lem:reflection24}
and~\ref{lem:lines24}. We give the construction also for
a finite list of additional forbidden values of \(T\) in an
extension of \(\Q\), to be used below. Put
\[
 k=2d+2,\qquad m=2k+2,\qquad N=2m,\qquad
 \lambda=a_1a_2a_3\prod_{i<j}p_{ij}.
\]
For each test at \(P_i=(r_i,s_i,1)\) take an integral primitive
element \(\theta_i\) for the field obtained by adjoining to \(\Q\)
the square roots of \(a_1,a_2,a_3,r_i,s_i\).
Fix the square roots throughout. By translating these primitive
elements by integers make their minimal polynomials \(f_i\)
distinct and avoid zero and all forbidden values at every root.
Write \(F=\prod_i f_i\), \(S=F^m\).

Choose \(c_1,c_2,c_3\in F\Z[T]\), nonzero and of degree
less than \(\deg S\), so that
\begin{equation}\label{eq:weights43}
 \frac{\lambda}{F}
 \left(\frac{c_1}{\sqrt{a_2}\sqrt{a_3}},
       \frac{c_2}{\sqrt{a_1}\sqrt{a_3}},
       \frac{c_3}{\sqrt{a_1}\sqrt{a_2}}\right)
 \equiv D(\sqrt{r_i},\sqrt{s_i},1)
                \pmod {(T-\theta_i)^{k+1}}
\end{equation}
for one positive integer \(D\). Indeed the Taylor map
\(\Q[T]/(f_i^{k+1})\to\Q(\theta_i)[u]/(u^{k+1})\),
\(T\mapsto\theta_i+u\), is an isomorphism by conjugacy and
dimension. Interpolate \(c_j/F\) first with \(D=1\) by the
Chinese remainder theorem, using representatives of degree
less than \((k+1)\deg F\). Clear denominators simultaneously
and add \(F^{k+1}\) to any zero representative.

Set \(P_*=(c_1,c_2,c_3+S)\), and let \(s\) be the sum of
the three coordinate degrees of \(P_*\). Use
\[
 \begin{split}
 K&=\lambda(1+T^b F^N),\\
 \ell_i&=2a_i c_i-\lambda c_j c_k+a_iF^N(T^{b_i}+n_i)
 \quad(\{i,j,k\}=\{1,2,3\}).
 \end{split}
\]
Here the subscript \(k\) in the product denotes the remaining
coordinate. Take positive exponents successively so large that
\[
 2s<\deg\ell_1,\quad s+\deg\ell_1<\deg\ell_2,\quad
 s+\deg\ell_2<\deg\ell_3,\quad s+\deg\ell_3<\deg K .
\]
Use the equation
\begin{equation}\label{eq:cubic43}
 f(U)=f(P_*),\qquad
 f(U)=\sum_i a_iU_i^2-KU_1U_2U_3-\sum_i\ell_iU_i.
\end{equation}
The integers \(n_i\) can be chosen to give a smooth projective
surface. At infinity the surface is smooth away from the vertices of
the triangle by a spatial partial derivative, and
at the vertices the homogenizing partial is nonzero. At \(T=0\)
put \(g=\sum_i a_iU_i^2-\lambda U_1U_2U_3\). Affine singularities
require \(\ell(0)=\nabla g(U)\) and
\[
 g(U)-g(P_*(0))-\nabla g(U)\cdot(U-P_*(0))=0 .
\]
This last polynomial has nonzero cubic term. The closure of the
gradient image of its zero set has dimension at most two. As
\(F(0)\ne0\), the choices of \(\ell(0)\) are Zariski dense.
A smooth specialization gives generic smoothness by properness
of the projective singular locus over the base. The smooth
projective hypersurface is geometrically integral, since any
two components would meet.

For the moment write \(U_i=c_i+S u_i\). At every Vieta step
the \(u_i\) are transformed by integral polynomials, since
\(a_i\mid K,\ell_i\) coefficientwise and
\(Kc_jc_k+\ell_i-2a_ic_i\) is divisible by \(a_i F^N\).
Modulo \(F^m\) the replacement is
\[
 u_i\longmapsto -u_i+(\lambda/a_i)(c_j u_k+c_k u_j).
\]
Consequently in coordinates \(\widetilde u_i=\sqrt{a_i}u_i/\sqrt{a_3}\)
the initial column is \((0,0,1)^{\mathsf t}\) and the matrices are
exactly the reflections of Lemma~\ref{lem:reflection24}, with
\((A,B,C)\) given by the left side of~\eqref{eq:weights43}
multiplied by \(F\). These square roots enter the proof only.

For an orbit point satisfying \(u_1=F^kX,\ u_2=F^{k+1}Y\)
with polynomial quotients, the readings are
\begin{equation}\label{eq:read43}
 \begin{aligned}
 X(\theta_i)&=\frac{\sqrt{a_3}}{\sqrt{a_1}}D^k\sqrt{r_i}\,p(P_i),\\
 Y(\theta_i)&=\frac{\sqrt{a_3}}{\sqrt{a_2}}D^{k+1}\sqrt{r_i}\,q(P_i).
 \end{aligned}
\end{equation}
In fact \(F\) is a local parameter at \(\theta_i\).
The reflection arguments are linear in this parameter through
order \(k+1\) by~\eqref{eq:weights43}. The two coefficients thus
come from the homogeneous parts of degrees \(k,k+1\).
Conversely the word in the second part of
Lemma~\ref{lem:reflection24} gives both divisibilities
and \(u_3\equiv1\bmod F\).

Divide~\eqref{eq:cubic43} after translation by \(S^2\).
The linear terms about the centre have coefficients divisible
by \(F^N\) before translation. Hence
\[
 \sum_i a_i u_i^2-\lambda(c_1u_2u_3+c_2u_1u_3+c_3u_1u_2)
              \equiv a_3\pmod {F^m}.
\]
Put \(W_1=1+\lambda(c_1u_2+c_2u_1)/(2a_3)\).
On the branch \(u_3\equiv1\bmod F\), completion of the square gives
\begin{equation}\label{eq:square43}
             u_3\equiv W_1-\frac{a_1}{2a_3}F^{2k}X^2
                          \pmod {F^{2k+1}} .
\end{equation}
Indeed \((W_1-1)^2,u_2^2,c_3u_1u_2\) vanish to order
at least \(2k+2\), and the root congruent to one is unique
over \(\Q[T]/(F^{2k+1})\).

Rewrite the tests by~\eqref{eq:read43} as \(B_i(X,Y,e)=0\)
or \(X^2+B_i(X,Y,e)=0\), with \(B_i\) affine linear over
\(\Q(\theta_i)\). Both multipliers in the readings are nonzero.
Write \(F_2\) for the product of the square-test factors.
Interpolate affine linear \(G_0,G_1\) in \(X,Y,e\) over \(\Q[T]\).
At a linear test require \(G_0(\theta_i)=B_i\). At a square test
require \(G_0\equiv0\bmod f_i^2\) and
\(G_1(\theta_i)=a_1B_i/(2a_3)\).
Choose a positive integer \(D_1\) clearing all coefficients of
\(G_0,G_1,W_1\). Use the affine substitution
\begin{equation}\label{eq:sub43}
 \begin{aligned}
 u_1&=F^k X,\qquad u_2=F^{k+1}Y,\\
 u_3&=W_1+F^{2k-1}G_0+F^{2k}G_1+F^{2k}F_2 Z/D_1 .
 \end{aligned}
\end{equation}
Insert \(U_i=c_i+S u_i\) in~\eqref{eq:cubic43} and clear
numerical denominators to obtain \(H\). This affine change is
invertible over \(\Q(T)\) for each input. In particular it preserves
smoothness of the projective closure and the cubic degree.

\subsection{Recovering every coordinate}

\begin{proof}[Proof of Theorem~\ref{th:twist43}]
Choose the data of Lemma~\ref{lem:boundary43} and take \(T=t\).
Suppose \(X,Y,Z\in R\) solve the equation. At a boundary point
\(P\ne Q\), the first two \(U_i\) belong to \(B'((x_P))\).
The third may appear to involve a forbidden denominator \(D_1\).
In fact \(D_1 U_3\) belongs to the same ring, and
\eqref{eq:cubic43} divided by \(a_3\) is monic in \(U_3\).
Here is a direct check of integrality of its coefficients as a
series. For each height-one valuation of the Noetherian normal
domain \(B'\), their valuations are bounded below by
\(-v(D_1)\). The minimum valuation of a product of two nonzero series with
bounded denominators is the sum of their minima,
since after scaling to minimum zero the reductions multiply
in a Laurent series field. A negative minimum for \(U_3\) would
therefore make its square the unique term of lowest valuation.
Thus all the coefficients belong to every height-one localization,
hence to \(B'\) by the intersection theorem for normal Noetherian
domains~\cite{Normal43}. The zero series causes no difficulty.

Now \(K(t)\) specializes to \(\lambda\) at \(P\).
Lemma~\ref{lem:poles43} proves that all three \(U_i\) are regular
there. Since \(F(0)\ne0\), the \(u_i\) are regular there too.
The \(U_i,u_i\) are already regular away from \(\Delta\).
All six functions are therefore regular outside \(Q\).
This property persists under each Vieta involution, including
for the normalized coordinates by the divisibilities above.

Use degree \(-\operatorname{ord}_Q/\bigl(-\operatorname{ord}_Q t\bigr)\)
on nonzero functions regular off \(Q\). It is nonnegative
because a global regular function on a projective integral
curve is algebraic over the base field and is a unit if nonzero.
It agrees with ordinary degree on \(\Q[t]\). Each \(U_i\)
is nonzero since \(c_i\ne0\) and \(\deg c_i<\deg S\).
Let \(b'\) be the sum of their degrees. If \(b'\le s\), the
two triple products in~\eqref{eq:cubic43} agree. Otherwise
their difference after multiplication by \(K\) has degree
at least \(\deg K\), strictly greater than every other term.
The three linear terms of the difference then force agreement
with \(P_*\) successively in coordinates \(3,2,1\), by the
degree gaps and nonnegativity of the degree of each nonzero
difference.

If \(b'>s\), the right side and all linear terms have degree
less than \(\deg K+b'\). The largest coordinate degree \(r\)
satisfies \(2r\ge\deg K+b'\), so is unique and equality holds.
The constant term of its quadratic has degree strictly less
than \(2r\). Its Vieta replacement thus strictly reduces \(b'\).
Degrees are discrete, so descent ends at \(P_*\).
Reversing the word proves \(U_i,u_i\in\Z[t]\).

The inverse of~\eqref{eq:sub43} gives rational functions of \(t\).
Any rational function of \(t\) regular away from \(Q\) is a
polynomial in \(t\) if its coefficients are rational. Indeed
a nonconstant reduced denominator has a zero over a finite value
of \(t\), since the nonconstant map to the projective line is
surjective, and the numerator is coprime to it. For \(X,Y,Z\)
regularity away from \(Q\) follows from the regularity of the
\(u_i\) at the extra boundary points and \(F(0)\ne0\), and from
membership in \(R\) elsewhere. Monic division gives
\(X,Y\in\Z[t]\), then \(Z\in\Z[t]\) by dividing
\(D_1(u_3-W_1-F^{2k-1}G_0-F^{2k}G_1)\) by \(F^{2k}F_2\).

It is now legitimate to read the word at the algebraic test
points. Comparison of~\eqref{eq:square43} with~\eqref{eq:sub43}
at order \(2k-1\) at linear tests and \(2k\) at square tests
gives precisely the conditions on \(p,q\). Thus \(e\in K_0\).
Conversely, for \(e\in K_0\) take the forms and word of
Lemmas~\ref{lem:lines24} and~\ref{lem:reflection24}.
They give integral polynomial \(X,Y\) by the stated divisibilities.
The same comparison at each irreducible factor gives divisibility
by \(F^{2k}F_2\) over \(\Q[t]\), hence over \(\Z[t]\) after
multiplying by \(D_1\). This supplies \(Z\).

For density, a word whose reflection matrix is the identity
modulo \((A,B,C)^m\) preserves the normalized column modulo
\(F^m\), hence all the divisibilities defining \(X,Y,Z\).
These words form a normal subgroup of the free product of
the three involutions. It has a nonempty reduced word \(h\)
beginning and ending with letter \(2\). Indeed apply
Lemma~\ref{lem:reflection24} with \(2d'+2=m\), any allowed
nonzero first form and zero second form. Its matrix has a
nonzero degree-\(m\) term. After reduction conjugate by a
letter different from the two ends, and then by \(2\) if needed.

From the seed, at each step of a reduced word the changed
coordinate acquires degree \(\deg K\) plus the sum of the
two unchanged degrees and becomes the unique maximum.
This follows first from the gaps and then by induction since
the previous maximum is unchanged. Start at one solution
and choose \(i\in\{1,3\}\) different from the last applied
letter of its reduced word. Let \(g_n\) alternate \(1,3\)
for \(2n\) letters, with \(i\) leftmost. Apply
\(g_n h g_n^{-1}\) to this solution. There is no cancellation.
The second degree tends to infinity after \(h\). The outer
\(2n\) changes keep it fixed and increase the maximum by
at least that degree at each step. Thus the final degree
of coordinate \(i\) is at least \(2n\) times that of coordinate
two. For any nonzero polynomial in these two coordinates over
\(\Q[t]\), the lexicographically largest monomial, taking \(i\)
first, eventually has strictly largest degree after evaluation.
The projection is dense in the plane. Since the surface is
integral of dimension two, this proves density on the surface.
\end{proof}

\subsection{Prescribed parameters and arbitrary monomial roots}

\begin{corollary}\label{cor:twist43}
Let \(D\) be a characteristic-zero domain finitely generated
as a ring.
\begin{enumerate}
\item For any \(0\ne L(T)\in D[T]\) one can take \(t=T\)
in \(D[T,1/L(T)]\).
\item A single choice of \(H\) depending on \(D\) works for
every torsion-free abelian group \(G\) and every \(0\ne g\in G\)
in the group ring \(D[G]\), with \(t=[g]\).
\end{enumerate}
In both cases the equality of solution sets, smoothness and
density in Theorem~\ref{th:twist43} hold. They persist in any
intermediate ring containing \(\Z[t]\).
\end{corollary}
\begin{proof}
For (i) use the projective line over \(\operatorname{Frac}D\)
with \(Q=\infty\). At each distinct geometric root \(z\) of
\(L\), use \(x=T-z\) and include the coefficients of the
generators, the roots, the inverse leading coefficient and
the inverse nonzero differences of roots in
Lemma~\ref{lem:res43}. This gives integral expansions there.
Avoid these roots when choosing \(F\), and take \(b\) in \(K\)
so \(K(z)\ne0\) for every root. For example, first fix any
sufficiently large \(b\) and replace \(T^b\) by \(cT^b\)
for a positive integer \(c\) outside a finite set. Then
\(K(z)\) still reduces to zero at the three primes.
The local argument and descent at infinity apply verbatim
with \(F(z)\ne0\).

For (ii) use the construction for the single removed point
\(0\), choosing \(B\) to contain the ring generators of \(D\).
The group generated by \(g\) and the supports of a solution
is free abelian of finite rank. In a suitable basis \(t=x^j\)
for one Laurent variable \(x\) and \(j\ge1\). Enlarge \(B\)
by the other Laurent variables. This preserves normality and
the three residue maps, sending those variables to one.
The pole argument at \(x=0\) now applies without a change of
weights or tests. At infinity use degree in \(x\) divided by
\(j\). The rest of the proof gives exactly \(\Z[x^j]\)
coordinates. Density persists upon extending the ground field,
as any polynomial relation over an extension splits into
relations over the original field by linear independence.
\end{proof}

\begin{example}
Take \(D=\Z[i]\), \(G=\Q\), \(g=1\). One can use
\((p_{12},p_{13},p_{23})=(5,13,17)\) and
\((a_1,a_2,a_3)=(1,2,6)\). The images of \(i\) can be
\(2,5,4\), respectively. The three ratios are \(3,7,14\)
in their respective residue fields, all nonsquares.
The choice of exponents in a solution is unrestricted apart
from finite support.
\end{example}

\begin{corollary}\label{cor:quot43}
Let \(A\) be any commutative unital ring with a quotient \(R\)
as in Theorem~\ref{th:twist43}. A fixed family of ternary
cubics over a named copy of \(\Z[t]\subset A\) has solvability
set \(K_0\) in \(A\).
\end{corollary}
\begin{proof}
Lift the chosen parameter to \(A\). It remains transcendental
by reduction. Every positive instance lifts by its polynomial
solution and every solution reduces to one in \(R\).
This argument makes no assertion of coordinate equality in \(A\).
\end{proof}

\clearpage
\section[Allowing all rational denominators]{Ternary cubics over subrings and radical extensions over the rationals}
\label{sec:vertical44}

The coefficients of a function in a finitely generated ring
lie in a fixed arithmetic model. This fails even for
\(\Q[x,x^{-1}]\). A proposed solution can have poles at every
prime chosen in advance for a residue test. We first rule out
such poles on the special fibre of a curve model. The argument
uses the divisor of a logarithmic differential and works with
the same cubic for curves of unbounded genus once the quadratic
weights have been fixed.

\begin{theorem}\label{th:vertical44}
Let \(A\) be an integral domain of finite type over \(\Q\) and
\(R\subseteq A\) a unital subring containing an element
transcendental over \(\Q\). There exist a transcendental
\(t\in R\) and a polynomial \(H\in\Z[T,e,X,Y,Z]\) of total
degree three in \(e,X,Y,Z\) such that for every \(e\in\mathbb N\)
\[
 \{(X,Y,Z)\in R^3:H(t,e,X,Y,Z)=0\}
 =
 \{(X,Y,Z)\in\Z[t]^3:H(t,e,X,Y,Z)=0\}.
\]
This set is nonempty precisely for \(e\in K_0\), in which case
it is Zariski dense on the surface. Over \(\Q(t)\) every member
has smooth projective closure. The members are affinely
isomorphic over this field.
\end{theorem}

In particular \(R\) may itself be a positive-dimensional
affine domain over a number field. No finite generation of
\(R\) is required. The choice of the family is for each ring
separately. For an arbitrary subring given without effective
data we assert no uniform procedure for finding \(t\).

\begin{example}\label{ex:open44}
In \(R=\Q(i)[x,1/(x(x-1))]\) take as a preliminary function
\(v=x(x-1)\). Its only pole is at infinity and its two
other boundary values are zero. With \(g=0\) and three
boundary points the required inequality below is \(2>1\).
Only \(-1/4\) is a finite branch value, so the values \(1,2\)
are unramified in characteristic zero. For example the
three primes \(5,13,17\) and weights \(1,2,6\) can be used
after multiplying \(v\) by \(3\). The two discriminants
of \(3x(x-1)=1,2\) are \(21,33\), both units at these
primes. The boundary sections \(0,1,\infty\) are disjoint
there. For the polynomial \(H\) constructed below the final
parameter is \(t=M+3x(x-1)\), with \(M\) any sufficiently
large multiple of \(5\cdot13\cdot17\). The three primes
control arbitrary denominators of the unknown functions,
including powers of these very primes.
\end{example}

\subsection{A cubic with two prescribed fibres}

For any three positive integral weights \(a_i\), put
\(\lambda=a_1a_2a_3\). We specify a variant of
\eqref{eq:cubic43} and \eqref{eq:sub43} depending only on
these weights and the fixed circuit. Two properties will be
used at every odd prime away from \(\lambda\). At \(T=1\)
the three translated centres have simple zeros, and at \(T=2\)
the triple coefficient has at least a double zero.

Choose the same test fields as in~\eqref{eq:weights43},
allowing a finite enlargement. We can require
\[
                      F(0),F(1),F(2)\in\{1,-1\}.
\]
Indeed let \(b_i\) be integral primitive elements for the
test fields, translated so that no two are conjugate.
Take \(u_i^2-b_i u_i+1=0\) and then
\(\theta_i(\theta_i-1)(\theta_i-2)=u_i\).
The field of \(\theta_i\) contains \(b_i\) and the three
factors of the product are algebraic integer units.
Their norms prove the assertion for each minimal
polynomial. Conjugate \(\theta_i\)'s would give conjugate
\(b_i\)'s. We use \(u_i\) here only for this construction.

Keep \(k,m,N\) as in~\eqref{eq:weights43}, and now use
\[
       S=(F(T)(T-1))^m,\qquad
       K=\lambda\big((1-S^2)^2+T^b S^2(T-2)^2\big).
\]
Here \(b>0\) will be large. Retain the interpolation
\eqref{eq:weights43}. Add \(F^{k+2}\) times an integral
linear polynomial to each centre \(c_i\) to make
\(c_i(1)=0,\ c_i'(1)=1\). This is possible since \(F(1)\)
is a unit. Each centre still has degree below \(\deg S\).
Take
\[
 \ell_i=2a_i c_i-\lambda c_jc_l+a_i S^2(T^{b_i}+n_i),
 \qquad \{i,j,l\}=\{1,2,3\},
\]
and choose \(b_1,b_2,b_3,b\) in this order for the same strict
degree inequalities as before, using the new seed
\((c_1,c_2,c_3+S)\). We have
\[
 K\equiv\lambda\bmod S^2,\quad K(0)=0,\quad
 K(1)=\lambda,\qquad (T-2)^2\mid K.
\]
For smoothness take any integral specialization away from the
zeros of \(KS\). The gradient argument following
\eqref{eq:cubic43} applies there by varying \(n_i\).
All choices through this step can be made effectively.

Use \eqref{eq:sub43} without changing the powers of \(F\)
there, with \(U_i=c_i+S u_i\). This defines \(H\).
The three Vieta maps are integral polynomial maps both in
the \(U_i\) and in the \(u_i\), since \(K-\lambda\) and the
error terms in \(\ell_i\) are divisible by \(S^2\) with the
required weights. Their action modulo \(F^m\) in the latter
coordinates is unchanged, as \(F^m\mid S\). Consequently the
readings~\eqref{eq:read43} and~\eqref{eq:square43}, both
directions of the circuit test on the polynomial orbit,
and the density proof of Theorem~\ref{th:twist43} all apply.
We will use the following precise implication from that proof.
If the six functions \(U_i,u_i\) are regular away from one
closed point \(Q\) on the original curve, where \(t\) has its
only pole, degree descent recovers the seed. If the original
three coordinates are also regular away from \(Q\), inverse
monic division puts them in \(\Z[t]\). The estimates used
there need only \(\deg c_i<\deg S\), the degree gaps and the
integrality of the Vieta maps. No residue characteristic
condition enters this final descent.

\subsection{A bound at the generic point of the special fibre}

\begin{lemma}\label{lem:vertical44}
Let \(\mathcal V\) be a discrete valuation ring with
fraction field of characteristic zero and residue field of
odd characteristic prime to \(\lambda\). Let
\(\mathcal C/\mathcal V\) be a smooth projective curve
with geometrically integral fibres of genus \(g\).
Remove \(s\) disjoint sections, writing \(\mathcal U\)
for the complement. Suppose \(t:\mathcal C\to\mathbb P^1\)
is a morphism, finite valued on \(\mathcal U\), whose
fibres over \(1,2\) are finite étale of the same degree
\(d\) and lie in \(\mathcal U\). Assume
\[
                            d>2g-2+s,\qquad d\ge1 .
\]
Let \(U_i,u_i\) be regular functions on the generic fibre
of \(\mathcal U\) related by \(U_i=c_i(t)+S(t)u_i\) and
satisfying~\eqref{eq:cubic43} with the new data.
Then every \(U_i\) has nonnegative valuation at the
generic point of the special fibre.
\end{lemma}

\begin{proof}
Write \(w\) for this valuation, normalized on a uniformizer
\(\pi\) by \(w(\pi)=1\). Any function regular on the generic
open curve with \(w\ge0\) is regular on \(\mathcal U\).
Indeed there are no other vertical divisors, and the
model is regular, so the height-one criterion applies.
On the subscheme \((t-1)^2=0\) such a \(U_i\) agrees
with \(t-1\) on the generic fibre. It does so on the
whole subscheme since this first infinitesimal neighbourhood
is flat over \(\mathcal V\). Locally along the fibre \(t-1\)
is an étale parameter and the two successive quotients are
the structure sheaf of the finite étale fibre. It follows
that \(w(U_i)>0\) is impossible, for the reduction of \(t-1\)
on that neighbourhood is nonzero. This also excludes an
identically zero coordinate. The argument works after each
Vieta move.

Let \(r\ge q\ge h\ge0\) be the three pole orders \(-w(U_i)\).
The reduction of \(K(t)\) is nonzero as a function, so
\(w(K(t))=0\). Suppose \(r>0\). If \(r>q\), the only
possible balance is \(2r=r+q+h\), and the Vieta replacement
in the largest coordinate lowers the maximum exactly as
in Lemma~\ref{lem:poles43}. If \(r=q\) then \(h=0\).
Let \(i,j\) be the two maximal indices and \(l\) the third.
On the special fibre put
\(z=\overline{\pi^r U_i}/\overline{\pi^r U_j}\).
The leading relation is
\begin{equation}\label{eq:log44}
            a_i z+a_j/z=\overline K(\bar t)\,\overline U_l .
\end{equation}
Both \(z\) and \(1/z\) are integral over the smooth open
special fibre by the two monic quadratics obtained from
this relation. Hence \(z\) is a unit there.

Pass to an algebraic closure of the residue field.
The differential \(dz/z\) has at most simple poles along
the \(s\) removed points. At each of the \(d\) points
over \(2\), the right side of~\eqref{eq:log44} vanishes
to order at least two. Since \(a_i-a_j/z^2=2a_i\) at
such a zero, \(dz/z\) vanishes there. At a point over
\(1\) the right side has a simple zero by the first-order
condition just proved and \(K(1)=\lambda\). Thus the
differential is nonzero. The degree \(2g-2\) of its
divisor~\cite{Diff44} gives \(d\le2g-2+s\), a contradiction.

The tied case has been excluded. The positive integer
maximum therefore drops until all \(U_i\) are integral
at \(w\). Reversing the moves preserves this integrality.
\end{proof}

\subsection{The curve and its reductions}

\begin{lemma}\label{lem:curve44}
For \(R\subseteq A\) as in Theorem~\ref{th:vertical44},
put \(L=\operatorname{Frac} R\). There is a field
\(E\subset L\) finitely generated over \(\Q\) and a
smooth projective geometrically integral curve \(C/E\)
with function field \(L\) such that all poles of elements
of \(R\) belong to a finite nonempty set \(\Delta\) of
closed points. For any \(Q\in\Delta\) at which some
element has a pole, there exists \(v\in R\) with a pole
only at \(Q\), vanishing at all other points of \(\Delta\).
We can take \(\deg(v:C\to\mathbb P^1)\) arbitrarily large
and require \(1,2\) to be unramified values of \(v\).
\end{lemma}

\begin{proof}
Every intermediate field between \(\Q\) and
\(\operatorname{Frac} A\) is finitely generated over \(\Q\).
Indeed take a transcendence basis of the intermediate field
and extend it to one of the ambient field. Adjoining the
extra independent variables does not change the degree of
the algebraic extension over the first rational function
field, so this degree is finite. Choose a transcendence
basis for \(L/\Q\) in \(R\). Let \(E_0\) be generated
over \(\Q\) by all but its last member and let \(E\) be
the relative algebraic closure of \(E_0\) in \(L\).
It is finite over \(E_0\), and the smooth projective
model \(C/E\) is geometrically integral.

To bound the poles, choose independent variables
\(\boldsymbol y\) over \(L\) making \(\operatorname{Frac} A\)
finite over \(L(\boldsymbol y)\). Take monic equations
over this last field for finitely many \(\Q\)-algebra
generators of \(A\). Outside finitely many points of \(C\)
all their coefficients are integral for the Gauss extension
of the point valuation to \(L(\boldsymbol y)\).
Indeed each nonzero coefficient of each numerator and
denominator in \(\boldsymbol y\) has only finitely many
zeros and poles. Thus all of \(A\) is integral over
that valuation ring in the ambient field, so \(R\)
lies in the valuation ring on \(L\). Let \(\Delta\) be
the set of actual poles. It is nonempty since the last
basis element is nonconstant.

Choose a finite list \(r_i\in R\) generating \(L\) as
a field over \(E_0\) and witnessing a pole at every point
of \(\Delta\). This choice ensures that the normalization
of \(E_0[r_i]\) is the ring of the complement of \(\Delta\).
In fact the missing points of the normal affine curve are
exactly those where a generator has a pole, by the valuation
criterion for the integral closure. This construction has
the same curve over the enlarged constant field \(E\).
Apply the conductor and Riemann--Roch argument of
Lemma~\ref{lem:boundary43} to the finitely generated
ring consisting of the chosen \(\Z\)-algebra generators
\(r_i\) and the basis elements used for \(E_0\).
In clearing denominators one uses only elements of \(E_0\),
so the resulting function belongs to \(R\). Raising it to
a positive power increases its degree without changing the
required pole and zeros. Finally multiply by a nonzero
integer avoiding the finitely many scalings which send
a nonzero finite branch value to \(1\) or \(2\).
\end{proof}

\begin{lemma}\label{lem:model44}
For the data of Lemma~\ref{lem:curve44}, pass to a finite
extension \(E'/E\) splitting the boundary points.
There are infinitely many odd rational primes \(p\)
and embeddings \(E'\hookrightarrow\Q_p\) for which
the curve has a smooth projective model with geometrically
integral fibres over \(\Z_p\), the geometric boundary
points give disjoint sections, and \(v\) extends to a
morphism finite valued off these sections. The two fibres
over \(1,2\) are finite étale, avoid the sections and retain
their degree.
\end{lemma}
\begin{proof}
Spread out the curve, the morphism and the finitely many
marked points over a finite type subring of \(E'\) with
fraction field \(E'\)~\cite{Spread44}. After localizing
the base they have the indicated properties. More explicitly,
use a projective embedding, shrink for flatness and smoothness
and remove the images of the intersections of distinct
sections. Geometric irreducibility holds after shrinking
by~\cite{Irr44}, and the genus is fixed by flatness and
the Hilbert polynomial. The support of the polar divisor
outside the sections has constructible image missing the
generic point. Remove its closure. The same argument
applied to the fibres over \(1,2\), which are finite
étale on the generic fibre, gives the stated claims
by properness and openness of the étale locus.

Include the generators of this localized base in the
construction of Lemma~\ref{lem:res43} for \(E'\).
For each of the infinitely many resulting maps to
\(\F_p\), lift the images of the transcendence basis
to algebraically independent elements in the prescribed
residue classes in \(\Z_p\). This is possible successively
since the algebraic closure of a countable subfield inside
\(\Q_p\) is countable. The inverted polynomial remains
a unit and the primitive element has a simple residual
root by the inverted discriminant. Hensel lifting gives
the required embedding, because the minimal polynomial
remains irreducible over the isomorphic rational function
field. Base change yields the model.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:vertical44}]
Choose \(v\) in Lemma~\ref{lem:curve44} of degree
\(d>2g-2+s\), where \(s\) counts the \emph{geometric}
boundary points. Use three primes \(p_{ij}\) of
Lemma~\ref{lem:model44}. Choose the weights as in
Lemma~\ref{lem:poles43}, so that all are units and
\(-a_j/a_i\) is a nonsquare at \(p_{ij}\).
Construct the cubic above. Choose a positive integer \(M\)
divisible by the three primes and avoiding the zeros of
\(KS\), and put
\[
                              t=M+v .
\]
At the three special fibres the morphism \(\bar t\) is
\(\bar v\). Fibres over \(1,2\) are still finite étale
of degree \(d\) and disjoint from the sections. Indeed
these properties hold in a neighbourhood of each indicated
point on the special fibre of the target, by properness
and the unramified, flat local parameter criterion.
Equivalently the translated sections of the target lie
in the same étale locus since they have the same reductions.

Take a solution in \(R\) and form the \(U_i,u_i\).
They are regular off the boundary on the original curve.
At each model of Lemma~\ref{lem:model44}, Lemma~\ref{lem:vertical44}
removes all vertical poles of the \(U_i\). In particular
at any boundary section above \(P\ne Q\), their expansions
in a local parameter \(x\) have coefficients in \(\Z_p\)
with only finitely many negative powers. To see this,
multiply by a sufficiently high power of a local generator
\(x\) of the ideal of the section. No other horizontal
poles pass through its closed point, so the product is
regular by normality. Completion there gives
\(\Z_p[[x]]\) by smoothness and the section.

The pole orders at a fixed geometric boundary point are
independent of the chosen embedding. If the largest order
is positive and tied in coordinates \(i,j\), use the model
at \(p_{ij}\). Here \(K(t)\) has constant coefficient
\(K(M)\ne0\) reducing to zero. A third positive order
is impossible by dominance of the product. Otherwise
the ratio of leading coefficients solves
\[
           a_i z^2-K(M)b z+a_j=0,\qquad b\in\Z_{p_{ij}},
\]
as in Lemma~\ref{lem:poles43}. The ratio belongs to
\(\Q_{p_{ij}}\), hence to \(\Z_{p_{ij}}\) by integrality,
contradicting the chosen nonsquare. In case of a unique
maximum apply the Vieta replacement. All three integral
expansion conditions persist, since the replacements
are polynomial over \(\Z[t]\). The maximum drops and
reversal proves regularity.

At these same points \(S(M)\ne0\), so the \(u_i\) and
also \(X,Y,Z\) are regular by the inverse formulas.
We have proved regularity away from the \emph{single closed
point} \(Q\) on \(C/E\). The extension splitting the sections
was only used for the local tests. The degree descent on
\(C/E\) described above now proves the theorem.
\end{proof}

\begin{corollary}\label{cor:quot44}
Suppose a unital ring maps to a finite type \(\Q\)-domain
with image containing a transcendental element. A fixed
family of ternary cubics over one named copy of \(\Z[t]\)
has solvability set \(K_0\) in the original ring.
\end{corollary}
\begin{proof}
Apply the theorem to the image and lift its chosen parameter.
A solution maps forward, and a polynomial witness lifts by
evaluation. In particular any finite type \(\Q\)-algebra of
positive dimension qualifies by taking a positive-dimensional
prime quotient.
\end{proof}

\section[All monomial roots over fields]{All monomial roots and inverses over fields}
\label{sec:group44}

Over a Laurent polynomial ring the two prescribed fibres
also deal with inseparable power maps after reduction.
The two fibres can be distinguished by their multiplicities,
even when both derivatives vanish.

\begin{theorem}\label{th:group44}
Fix the positive integral weights \(a_1,a_2,a_3\), and use
the cubic \(H\) of Section~\ref{sec:vertical44}.
Suppose a characteristic-zero domain \(D\) has fraction
field \(L\) with the following property. For each \(i<j\)
there is a discrete valuation of \(L\) at which the weights
are units, the residue characteristic \(p_{ij}\) is odd
and \(-a_j/a_i\) is a nonsquare in the residue field.
The valuations need not be distinct. Let \(M\) be any
integer divisible by the \(p_{ij}\) with \(K(M)S(M)\ne0\).
For every torsion-free abelian group \(G\) and every
\(0\ne g\in G\) set \(t=M+[g]\) in \(D[G]\).
Then all conclusions of Theorem~\ref{th:vertical44}
hold with \(R=D[G]\) and this \(H,t\).
In particular all solutions have coordinates in
the polynomial ring \(\Z[t]=\Z[M+[g]]\), with only
nonnegative integral powers of the chosen monomial.
\end{theorem}

\begin{proof}
The supports of a solution, together with \(g\), generate
a free abelian group of finite rank. As in
Corollary~\ref{cor:twist43}, take a basis in which
\([g]=x^j\), \(j>0\), and treat the other Laurent variables
as constants. Extend each valuation by the Gauss rule in
these variables. The residue field is a purely transcendental
extension, so the required nonsquare remains a nonsquare.
Use the Gauss valuation in \(x\) on Laurent polynomials.

The first-order congruence at \(1\) from the proof of
Lemma~\ref{lem:vertical44} still excludes positive valuation
of any \(U_i\). Explicitly,
\[
            U_i\equiv t-1\pmod{(t-1)^2}.
\]
If \(U_i\) is integral for the Gauss valuation, it has
integral Laurent coefficients. The difference divided by
\((t-1)^2\) also has integral Laurent coefficients by
multiplicativity and the unit Gauss norm of \(t-1\).
Reduction gives a nonzero class modulo \((x^j-1)^2\).
No assertion of separability is needed here.

It remains to exclude tied positive pole orders in the
Gauss valuation. Relation~\eqref{eq:log44} gives a unit
\(z=c x^n\) in the Laurent ring of the residue field.
Here \(n\in\Z\), and \(p\) denotes the current residue
characteristic. At an algebraic root of \(x^j=1\)
the right side has a zero of order exactly
\(p^{\nu_p(j)}\) by the congruence, whereas at every
root of \(x^j=2\) its order is at least
\(2p^{\nu_p(j)}\). In particular \(n\ne0\).
All nonzero roots of
\(a_i c x^n+a_l c^{-1}x^{-n}\), with \(i,l\) the two
tied indices, have the same multiplicity. Indeed they
are the roots of a binomial of degree \(2|n|\) with
nonzero constant term, after multiplication by a unit.
Their common multiplicity is \(p^{\nu_p(n)}\). The two
orders are incompatible.

The strict maximum argument and reversal of the moves
now give integrality at all three Gauss valuations.
At \(x=0\) the constant \(K(M)\) is nonzero and reduces
to zero at each of them. The proof of
Theorem~\ref{th:vertical44} removes this last finite pole.
The inverse expressions remain regular there by \(S(M)\ne0\).
At infinity use degree in \(x\) divided by \(j\). The
one-pole descent gives \(\Z[M+x^j]=\Z[x^j]\) in all
three coordinates.
\end{proof}

\begin{example}\label{ex:padic44}
With the three weights equal to one this is a single cubic
for all \(\Q_p[G]\) with \(p\equiv3\bmod4\), and also for
all finite extensions of these coefficient fields of odd
residue degree. The reduction of \(-1\) remains a nonsquare.
For \(p=3,\ j=9\) the two orders in the proof are \(9\)
and at least \(18\). The differential of \(x^9\) in
characteristic three is identically zero, illustrating why
the order comparison is needed. With weights \(1,2,6\)
the example over \(\Z[i]\) extends to the full coefficient
field \(\Q(i)\), using the same three residue maps on the
Gaussian integers to define the valuations.
\end{example}

\begin{corollary}\label{cor:group44}
Every field finitely generated over \(\Q\) admits a fixed
choice of the cubic and the integer \(M\) in
Theorem~\ref{th:group44}. More generally, given a positive
integer \(b\), a list of \(1+\lfloor\log_2 b\rfloor\)
cubics suffices for every coefficient field of degree
at most \(b\) over \(\Q\), with \(M\) allowed to depend
on the field.
\end{corollary}
\begin{proof}
For a finitely generated field take three embeddings into
\(\Q_p\) at distinct odd primes as in
Lemma~\ref{lem:model44}, using only its last paragraph.
The three weights can then be chosen by the Chinese
remainder theorem.

For the second assertion take the indicated number of
triples \((1,r_l,s_l)\), using pairwise distinct odd primes
throughout the list. Call a triple bad if one of
\(-r_l,-s_l,-r_ls_l\) is a square in the coefficient
field. From each bad triple choose one such radicand.
The chosen rational square classes are independent, since
the prime supports of the triples are disjoint. Thus
\(h\) bad triples force a multiquadratic subfield of
degree \(2^h\). At least one triple is good. For each of
its three ratios, Chebotarev applied to the corresponding
quadratic extension of the coefficient field gives a
finite place of odd residue characteristic away from the
weights with nonsquare reduction~\cite{TZ}. This supplies
the required valuations. The excluded roots of \(KS\)
are finite, so \(M\) can be chosen.
\end{proof}

\section[Two radical towers and infinitely many poles]{Two radical towers and infinitely many allowed poles}
\label{sec:radical45}

We modify the cubic \(H\) of Section~\ref{sec:vertical44} with
\(a_1=a_2=a_3=1\). Neither the polynomial nor its parameter
will change when we adjoin more radicals or allow more
denominators. The two radicals are related by addition, and
the finite curves in the construction have unbounded genus.

Let \(L\) be a field of characteristic zero. Suppose it has
discrete valuations with uniformizers \(5\) and \(13\), respectively.
Let \(\mathcal P\) be any set of odd rational primes \(p\)
for which \(L\) has a discrete valuation with uniformizer
\(p\) and residue field in which \(-1\) is not a square.
In particular \(p\equiv3\bmod4\). For \(t\) transcendental
over \(L\) and \(a=17/65\) put
\begin{equation}\label{eq:ring45}
 A(L,\mathcal P)=L\left[
 t^{1/n},\ (1-at)^{1/m},\ (t-p)^{-1}:
       n,m\ge1,\ p\in\mathcal P\right].
\end{equation}
Choose compatible roots of each of the first two elements
in an algebraic closure of \(L(t)\). Thus the root of order
\(dn\) raised to \(d\) is the root of order \(n\). We do
not adjoin other branches of the same root. The finite
presentations below also define the ring as a direct limit.

\begin{theorem}\label{th:radical45}
For every \(L,\mathcal P\) as above and every unital subring
\(\Z[t]\subseteq R\subseteq A(L,\mathcal P)\), the same
\(H\in\Z[T,e,X,Y,Z]\) of total degree three in \(e,X,Y,Z\)
satisfies, for \(e\in\mathbb N\),
\[
 \{(X,Y,Z)\in R^3:H(t,e,X,Y,Z)=0\}
 =
 \{(X,Y,Z)\in\Z[t]^3:H(t,e,X,Y,Z)=0\}.
\]
This set is empty for \(e\notin K_0\) and Zariski dense
on the surface for \(e\in K_0\). The projective closures
are smooth over \(\Q(t)\), and the affine surfaces are
isomorphic over \(\Q(t)\).
\end{theorem}

\begin{example}\label{ex:radical45}
Over \(\Q\) take all primes \(p\equiv3\bmod4\).
Consider \(n=m=6\) and the denominator \(t-3\). With
\(y^6=t,\ z^6=1-at\), the curve has degree \(36\)
over the \(t\)-line. Its point at infinity has ramification
index \(6\) and residue degree \(6\). The residue of \(y/z\)
satisfies \(X^6+65/17=0\). The fibre at \(3\) is a single
point of degree \(36\), but reduction of the affine equation
modulo \(3\) gives
\[
            y^6+z^6-1=(y^2+z^2-1)^3 .
\]
Put \(u=y^2\). On substituting \(z^2=1-au\) into the
original equation, the resulting polynomial divided by
\(3\) is
\[
   \frac{au^3+(1-au)^3-1}{3}
   =\frac{a(1-a^2)}3 u^3+a^2u^2-au
   \equiv u^3+u^2-u\pmod3 .
\]
The nonzero coefficient of \(u\) gives a discrete valuation
even though the fibre has multiplicity three. The smooth
point \((1,0)\) on the reduced conic then excludes a ratio
whose square is \(-1\) in \(\F_3\).
\end{example}

\subsection{The places at infinity and above a prime}

Fix positive integers \(n,m\) and a finite subset \(J\) of
\(\mathcal P\). Use the ring
\[
 A_J=L[y,z,(t-p)^{-1}:p\in J],\qquad
            t=y^n,\quad ay^n+z^m=1 .
\]
The equation in \(z\) is Eisenstein at a simple zero of
\(1-ay^n\) over \(\overline L\). Before localization the
affine curve is smooth, geometrically integral and finite
free of rank \(nm\) over the \(t\)-line. In particular
its coordinate ring is the integral closure of \(L[t]\)
in its function field.

\begin{lemma}\label{lem:places45}
On the smooth projective model there is just one closed
point above infinity and one above each \(p\in J\).
At the latter point the residue field \(L_p^*\) admits
a valuation extending the chosen valuation of \(L\) at \(p\)
whose residue field still has \(-1\) nonsquare.
\end{lemma}
\begin{proof}
Write \(g=\gcd(n,m)\). At any point over infinity the
pole order of \(t\) is a multiple of \(nm/g\). The function
\(y^{n/g}/z^{m/g}\) is a unit there, and the \(g\)-th
power of its residue is \(-65/17\). Eisenstein at \(5\)
forces residue degree at least \(g\). The degree formula
for extensions of discrete valuations~\cite{DVR45}
now gives uniqueness and equality in both bounds.

For \(p\in J\), let \(\alpha^n=p\) and
\(\beta^m=1-ap\). The degree of \(L(\alpha)/L\)
is \(n\) by Eisenstein at \(p\). We show that
\([L(\alpha,\beta):L(\alpha)]=m\).
For each prime \(h\mid m\), choose
\(\ell\in\{5,13\}\) different from \(h\). There is a
valuation of \(L(\alpha)\) over \(\ell\) with ramification
index prime to \(h\). Indeed write \(n=\ell^b r\) with
\(\ell\nmid r\). In \(L(\alpha^r)/L\) the local degrees
sum to \(\ell^b\), so at least one has ramification
index prime to \(h\). Over this valuation taking an
\(r\)-th root of the unit \(\alpha^r\) is unramified,
since the derivative is a unit at every residual root.
At the resulting place of \(L(\alpha)\), the normalized
valuation of \(1-ap\) is the negative of that ramification
index. Thus at \emph{every} extension to \(L(\alpha,\beta)\)
the new ramification index is divisible by \(h^{\nu_h(m)}\),
by taking valuations of the equation for \(\beta\).
Summing local degrees shows that \(h^{\nu_h(m)}\)
divides the field degree. This holds for each \(h\),
which proves the claim. The rank of the fibre is \(nm\),
so this field accounts for the whole fibre.

Complete \(L\) at \(p\), then adjoin \(\alpha\).
This is a totally ramified extension by Eisenstein.
Write \(m=p^b d\) with \(p\nmid d\). The unit \(1-ap\)
has a \(d\)-th root congruent to \(1\) by Hensel's lemma.
A \(p^b\)-th root of this unit root can be chosen in an
extension of odd degree, since a polynomial of odd degree
has an irreducible factor of odd degree. Its residue degree
is odd by completeness and the degree formula. This realizes
an embedding of \(L_p^*=L(\alpha,\beta)\) by the degree
calculation just proved. No odd-degree residue extension
can contain a root of an irreducible quadratic.
\end{proof}

In these applications of the degree formula the fraction
field extensions are separable. Over a discrete valuation
ring their integral closures are finite, and the sum of
the products of ramification index and residue degree equals
the field degree~\cite{DVR45}. We use no assumption that
\(L\) is a number field.

\subsection{A model with a multiple special fibre}

Suppose \(J\ne\varnothing\) and take \(p=\max J\).
Let \(\mathcal V\) be the chosen valuation ring at \(p\),
with residue field \(k\). The coefficient \(a\) is a unit
because \(5,13,17\) are all \(1\bmod4\). Put
\[
 B=\mathcal V[y,z]/(ay^n+z^m-1),\qquad
 q=p^{\min(\nu_p(n),\nu_p(m))},\quad N=n/q,\quad M=m/q .
\]
In the model calculation \(y,z\) denote the indeterminates
as well as their images. Use a bar for reduction modulo \(p\).

\begin{lemma}\label{lem:model45}
The ring \(B\) is normal. Its special fibre has just one
irreducible component, of multiplicity \(q\), with reduced
equation
\[
                        \bar a y^N+z^M=1.
\]
On the normalization of this reduced curve there is a point
over \(\bar t=1\) or \(\bar t=4\) with residue field of odd
degree over \(k\). It remains present on inverting all
\(t-p'\) with \(p'\in J\).
\end{lemma}
\begin{proof}
At least one of \(N,M\) is prime to \(p\). The reduced
equation is geometrically integral by Eisenstein, using a
simple root of \(1-\bar a y^N\) if \(p\nmid N\), and of
\(1-z^M\) otherwise. The original reduction is its \(q\)-th
power since \(\bar a\in\F_p\).

The hypersurface is Cohen--Macaulay, and the generic
fibre is smooth. To check normality by Serre's criterion
\cite{Normality45} it remains to check regularity at the
generic point of the special fibre. This is immediate
when \(q=1\). Otherwise localize the ambient polynomial
ring at the prime generated by \(p\) and
\(D=ay^N+z^M-1\). This is a two-dimensional regular
local ring with these parameters. Write \(u=y^N\).
Modulo \(D\) the defining equation becomes
\[
              au^q+(1-au)^q-1 .
\]
All coefficients are divisible by \(p\) and the coefficient
of \(u^{q/p}\) has valuation exactly one. Indeed
\(\binom q{q/p}=p\binom{q-1}{q/p-1}\), with the second
factor a unit modulo \(p\), as follows by expanding
\((1+X)^{q-1}\) modulo \(p\). After division by \(p\)
the resulting polynomial is nonzero at the generic point
of the reduced curve since \(u\) is transcendental there.
Thus the defining equation does not belong to \((p,D)^2\)
in the local ring. The quotient is a discrete valuation
ring, as required.

Write \(N=p^i N_0,\ M=p^j M_0\), with \(p\nmid N_0M_0\)
and \(\min(i,j)=0\). The normalization of the reduced
affine curve is
\[
 \bar a Y^{N_0}+Z^{M_0}=1,\qquad
             y=Y^{p^j},\quad z=Z^{p^i}.
\]
It is smooth and finite over the reduced curve. If \(i>0\)
then \(Y=y\) and both \(Z^{M_0}\) and \(Z^{p^i}\) are in
the old function field, so \(Z\) belongs to that field.
The case \(j>0\) follows by exchanging the roles. This
proves birationality.

The two values
\[
               1-a=48/65,\qquad 1-4a=-3/65
\]
have ratio \(-16\) unless they both reduce to zero, as
they do at \(3\). Thus for some \(c\in\{1,4\}\) both \(c\)
and \(1-\bar a c\) are squares in \(\F_p\), allowing zero.
A nonzero square belongs to a group of odd order because
\(p\equiv3\bmod4\). Any power of two can be extracted in
this group. An odd-order root can then be taken in an
extension of odd degree by selecting an odd-degree factor.
Consequently the equations
\[
                    Y^{N_0}=c,\qquad Z^{M_0}=1-\bar a c
\]
have a simultaneous solution over an odd-degree extension
of \(k\), by adjoining roots successively. There \(\bar t=c\)
since Frobenius fixes \(c\). No prime of \(J\) reduces to
\(1\) or \(4\) modulo its largest member \(p\). For \(p=3\)
both values reduce to \(1\), and for \(p>3\) the positive
representatives \(1,4\) are not primes. This proves the
last assertion.
\end{proof}

\subsection{Removing the allowed poles}

Here are the precise adjustments to the construction in
Section~\ref{sec:vertical44}. Denote its circuit exponent
\(m\) by \(m_*\) to keep it distinct from the root index.
Use \(T(T-1)(T-4)\) in the construction of the primitive
elements, so \(F(0),F(1),F(4)\) are units. Put
\[
 A_0=(T-1)(T-4),\quad S=(FA_0)^{m_*},\quad
 \lambda=4^{2m_*},\qquad K=\lambda+(T^b-1)S^2 .
\]
Use this \(\lambda\) in~\eqref{eq:weights43} and the
linear coefficients \(\ell_i\) of Section~\ref{sec:vertical44}.
In particular use \(W_1=1+\lambda(c_1u_2+c_2u_1)/2\)
in~\eqref{eq:sub43}. The three weights are one. The new constant \(\lambda\)
is a unit at every prime under consideration. We have
\(K(0)=0\) and \(K\equiv\lambda\bmod S^2\).
Make each \(c_i\equiv A_0\bmod A_0^2\) by adding
\(F^{k_0+2}\) times a polynomial of degree at most three,
where \(k_0\) denotes the interpolation index \(k\)
in~\eqref{eq:weights43}. This is possible over \(\Z\)
since \(F\) is invertible modulo \(A_0^2\) by the unit
resultant. The correction leaves the required jets
unchanged and \(\deg c_i<\deg S\).
Taking the same degree gaps and varying the constant terms
as before gives smoothness. The reflection calculation uses
the factor \(\lambda\) in the interpolation and
\(K\equiv\lambda\bmod S^2\), so the congruence tests,
integral Vieta moves and polynomial witnesses remain valid.

\begin{proof}[Proof of Theorem~\ref{th:radical45}]
Each solution is defined on one finite level \(A_J\), taking
common multiples of the finitely many root indices used.
For \(J\ne\varnothing\) take its largest prime \(p\). Use
the model above and write \(w\) for its vertical valuation.
Let \(B_J\) denote \(B\) with the indicated denominators
inverted. An element of \(A_J\) integral at \(w\) lies in
\(B_J\), by normality and uniqueness of the vertical divisor.

For each coordinate, before or after any sequence of Vieta
moves, we have
\[
                    U_i=A_0(t)+A_0(t)^2 h_i,
                         \qquad h_i\in A_J .
\]
Since \(w(A_0(t))=0\), integrality of \(U_i\) at \(w\)
implies \(h_i\in B_J\). Its reduction therefore gives
\(\overline U_i=\overline A_0(1+\overline A_0\overline h_i)\)
on the reduced open curve. Here \(\overline A_0\) is a
nonzero function vanishing at the point of
Lemma~\ref{lem:model45}. Its second factor is one there.
In particular \(w(U_i)>0\) is impossible, including when
the two zeros of \(A_0\) coincide in the residue field.

Also \(w(K(t))=0\) by \(K(1)=\lambda\).
As in Lemma~\ref{lem:vertical44} a unique largest
positive pole order falls under a Vieta move. In a tie
the remaining coordinate \(U_l\) has valuation zero and
the leading ratio \(\rho\) satisfies
\[
                     \rho+\rho^{-1}=\overline K\,\overline U_l .
\]
The ratio and its inverse are integral at the point on
the normalization from Lemma~\ref{lem:model45}, by their
monic quadratic. Evaluation there would give
\(\rho^2=-1\) in an odd-degree extension of \(k\).
This is impossible, and descent followed by reversal
proves \(U_i\in B_J\) for all three coordinates.

We now remove the horizontal point above \(p\). We have
\(K(p)>0\) by its formula and \(K(p)\equiv0\bmod p\).
If the largest pole order is uniquely attained, the same
replacement decreases it and preserves vertical integrality.
If a positive maximum is tied, the remaining coordinate
\(U_l\) is regular at this point because \(K(p)\ne0\).
It belongs to \(B_{J\setminus\{p\}}\) by the height-one
criterion. Indeed the only horizontal prime being restored
is the single point of Lemma~\ref{lem:places45}, and the
vertical valuation is unchanged. Consequently its value
\(b\in L_p^*\) there is integral at the valuation in that
lemma. Both radicals are integral and each remaining
\(p-p'\) is a unit. The leading ratio in \(L_p^*\)
would satisfy
\[
                       \rho^2-K(p)b\rho+1=0 .
\]
Reducing this monic equation gives the same nonsquare
contradiction. Reversal proves regularity of all \(U_i\)
above \(p\). Since \(p\ne1,4\) and \(F(p)\ne0\) by
\(F(0)=\pm1\), the inverse expressions for \(u_i,X,Y,Z\)
are regular there as well.

Thus the solution belongs to \(A_{J\setminus\{p\}}\).
Iteration removes all finite poles. The point at infinity
is a single closed point by Lemma~\ref{lem:places45}, so
the degree descent and monic division in the proof of
Theorem~\ref{th:twist43} apply without alteration. This
puts all coordinates in \(\Z[t]\). The converse, density
and smoothness follow from the polynomial construction.
\end{proof}

\begin{corollary}\label{cor:tower45}
For \(\mathcal P=\{p:p\text{ prime},\ p\equiv3\bmod4\}\)
the ring \(A(\Q,\mathcal P)\) has a computable presentation.
It admits no embedding into an affine \(\Q\)-domain. The
family of Theorem~\ref{th:radical45} already has undecidable
solvability on this one ring.
\end{corollary}
\begin{proof}
Represent elements at finite levels with denominator a
product of powers of \(t-p\). On passing to common multiples
of the indices, reduce the numerator in the free basis
\(y^i z^j\), \(0\le i<n,\ 0\le j<m\), over \(\Q[t]\).
This gives effective operations and equality. Choosing the
least equivalent code in a fixed enumeration gives a
computable presentation.

If there were such an embedding, the fraction field of
the affine domain would be finite over \(\Q(t,\boldsymbol x)\)
for some additional independent elements \(\boldsymbol x\).
Yet \(T^n-t\) remains Eisenstein at \(t\) over
\(\Q(\boldsymbol x)[t]\) for every \(n\), contradicting
this fixed degree. The decision assertion follows by varying \(e\).
\end{proof}

Even the smaller ring \(\Q[t,(t-p)^{-1}:p\in\mathcal P]\)
cannot embed in an affine \(\Q\)-domain. In such a domain
take generators integral over a polynomial ring in \(t\)
and a supplementary transcendence basis after inverting
one nonzero polynomial. At all but finitely many \(t-p\)
that polynomial has valuation zero. The inverse of \(t-p\)
cannot be integral at that valuation. This distinguishes
the role of the allowed poles from that of the radicals.

The genus of the finite level is
\((nm-n-m-\gcd(n,m)+2)/2\). Indeed the only branch values
are among \(0,1/a,\infty\), with respective geometric
fibre sizes \(m,n,\gcd(n,m)\), so the formula follows by
Riemann--Hurwitz~\cite{Diff44}. In particular the levels
\(n=m\) have genus \((n-1)(n-2)/2\). These growing genera
and the increasing number of allowed poles require no
change to the coefficients of the cubic.

\section[Infinitely many independent radical extensions]{Infinitely many independent radical extensions and infinitely many poles}
\label{sec:many46}

The two functions in~\eqref{eq:ring45} have three geometric
branch values between them. We now allow infinitely many
branch values. Each finite set of the new functions can
be assigned independent root orders, including orders with
a common prime divisor equal to the residue characteristic.
We work over \(\Q\) and use the same cubic as in
Theorem~\ref{th:radical45}.

For \(i\ge1\), take primes \(r_i,s_i\), all distinct,
congruent to \(1\bmod4\) and to \(2,3\) or \(4\bmod5\).
Put
\[
 q_i=5^{i-1},\qquad
 C_i(T)=\sum_{a=0}^4 T^{a q_i}=\Phi_{5^i}(T),\qquad
 h_i(T)=C_i(T)/(r_i s_i).
\]
Let \(\mathcal P\) be a set of primes \(p\equiv3\bmod4\).
For each \(i\) let \(M_i\) denote either all positive
integers or all positive odd integers. In the former case
we require
\begin{equation}\label{eq:square46}
 5\ \text{and}\ r_i s_i\ \text{are squares modulo every }
 p\in\mathcal P .
\end{equation}
With the convention on compatible roots in
Section~\ref{sec:radical45}, define
\begin{equation}\label{eq:many46}
 A=\Q\left[t^{1/n},\ h_i(t)^{1/m},\ (t-p)^{-1}:
      n,i\ge1,\ m\in M_i,\ p\in\mathcal P\right].
\end{equation}
If \(\mathcal P\) is empty, only the last family is omitted.

\begin{theorem}\label{th:many46}
For every choice in~\eqref{eq:many46} and every unital ring
\(\Z[t]\subseteq R\subseteq A\), the fixed polynomial
\(H\) of Theorem~\ref{th:radical45} satisfies
\[
 \{(X,Y,Z)\in R^3:H(t,e,X,Y,Z)=0\}
 =
 \{(X,Y,Z)\in\Z[t]^3:H(t,e,X,Y,Z)=0\}
\]
for all \(e\in\mathbb N\). In particular the projective
closures are smooth and the affine solution sets are empty
for \(e\notin K_0\) and Zariski dense for \(e\in K_0\).
One can take all \(M_i=\mathbb N_{>0}\) and an infinite
computable \(\mathcal P\), or take all odd orders at every
\(h_i\) and every prime \(3\bmod4\) as a pole.
Both choices admit computable presentations of \(A\).
\end{theorem}

To see that the first choice is possible, construct the primes
in stages. Take \(r_i,s_i\) in increasing order, larger than
all primes already used, congruent to \(1\) modulo \(4\)
and every earlier pole prime, and to \(2\bmod5\).
Choose the next pole prime larger still, congruent to
\(3\bmod4\) and to \(1\) modulo \(5\) and all auxiliary
primes chosen so far. The Chinese remainder theorem and
Dirichlet's theorem on primes in progressions justify each
step. Quadratic reciprocity gives~\eqref{eq:square46} in
both directions of this construction. Taking least choices
makes the lists computable. In the second choice just
enumerate the eligible auxiliary primes.

\subsection{Ramification and the horizontal fibres}

Use a finite set \(I\) of indices and levels \(n\ge1\),
\(m_i\in M_i\). Set
\[
 y^n=t,\qquad z_i^{m_i}=h_i(t),\qquad
 E=\Q(t)(y,z_i:i\in I),\qquad D=n\prod_{i\in I} m_i.
\]
The zeros of \(t,C_i(t)\) are simple and pairwise disjoint
over an algebraic closure, both in characteristic zero and
in every characteristic \(p\in\mathcal P\). Indeed the
nonzero zeros have exact orders \(5^i\). In characteristic
zero the affine equations give a smooth geometrically
integral curve, finite free of rank \(D\) over the line.
For integrality, adjoin one radical at a time. At a simple
zero of its radicand every preceding cover is unramified,
so the next equation is Eisenstein. Smoothness follows
because at most one root coordinate vanishes at a time,
and its radicand has nonzero derivative there. These
arguments also apply in characteristic \(p\) when the
orders are prime to \(p\).

\begin{lemma}\label{lem:degree46}
For \(b_i=1/(r_i s_i)\) for all \(i\), or \(b_i=h_i(p)\)
for all \(i\) and a fixed \(p\in\mathcal P\), adjoining
\(b_i^{1/m_i}\) to \(\Q\) has degree \(\prod_i m_i\).
In the second case the same degree holds over \(\Q(p^{1/n})\).
\end{lemma}
\begin{proof}
For \(\ell=r_i,s_i\) the valuation of \(b_i\) is \(-1\)
and all other \(b_j\) are units. In fact no \(C_j\) has
a root in \(\F_\ell\), since \(5\nmid\ell-1\).
The optional initial radical has degree \(n\) by Eisenstein
at \(p\) and its radicand is a unit at \(\ell\).

Induct on the number of radicals already adjoined. Their
field \(F\) has full product degree, including the optional
initial degree. For each prime \(l\mid m_i\) choose
\(\ell\in\{r_i,s_i\}\) distinct from \(l\). In \(F\)
first take just the \(\ell\)-parts of the preceding
root orders, by raising the roots to the complementary
parts. This intermediate field has degree a power of
\(\ell\), since the upper bounds for the two successive
degrees multiply to the known full degree. Some prime
over \(\ell\) there has ramification index prime to \(l\)
by the degree formula. The remaining roots of units
have orders prime to \(\ell\), so taking them is unramified.
At the resulting place of \(F\) the valuation of \(b_i\)
is prime to \(l\). Every extension of that place after
adjoining \(b_i^{1/m_i}\) has ramification index divisible
by \(l^{\nu_l(m_i)}\). By summing local degrees
this power divides the extension degree. Using all \(l\)
gives the claimed degree.
\end{proof}

\begin{lemma}\label{lem:horizontal46}
There is a single closed point above infinity and a single
closed point above each \(p\in\mathcal P\). The residue
field at the latter point has a place above \(p\) of odd
residue degree.
\end{lemma}
\begin{proof}
Above \(p\), Lemma~\ref{lem:degree46} gives a field of
degree \(D\), exhausting the fibre. Start over \(\Q_p\)
with \(p^{1/n}\), a totally ramified extension. Each
\(h_i(p)\) is a unit with residue \(1/(r_i s_i)\).
For an even order this residue is a square by
\eqref{eq:square46}, hence lies in a group of odd order.
Its required power-of-two root lifts by Hensel's lemma.
All remaining roots have odd order and can be taken
successively in extensions of odd degree, by choosing
odd-degree irreducible factors. These choices give a
place of the stated field by the full degree assertion.

At infinity put \(t=u^{-N}\), where \(N\) is a common
multiple of all orders, and let \(\gamma_i^{m_i}=1/(r_i s_i)\).
In \(\Q(\gamma_i:i\in I)((u))\) take
\[
 y=u^{-N/n},\qquad
 z_i=\gamma_i u^{-4q_iN/m_i}
       \big(u^{4q_i N}C_i(u^{-N})\big)^{1/m_i},
\]
where the last factor is the power series with constant
term one. The \(D\) basis monomials
\(y^a\prod z_i^{b_i}\), \(0\le a<n\), \(0\le b_i<m_i\),
are independent over \(\Q((u^N))\). Indeed distinct
tuples \((b_i)\) use independent constant monomials
\(\prod\gamma_i^{b_i}\) by Lemma~\ref{lem:degree46},
and for a fixed tuple the powers of \(y\) have distinct
orders modulo \(N\). Thus the tensor product with the
completed base field is a field, giving one place.
\end{proof}

\subsection{Several root orders divisible by the residue characteristic}

Let \(p\in\mathcal P\), and take the integral closure
\(B\) of \(\Z_{(p)}[t]\) in \(E\). It is finite. For
example the free span of the basis monomials is an
integral order and \(B\) lies in its trace dual, a finite
module by separability and normality of the base.
Inverting \(p\) gives the smooth affine ring above.

\begin{lemma}\label{lem:manyvertical46}
There is just one height-one prime \(\mathfrak p\) in
\(B\) over \(p\). The normalization of \(B/\mathfrak p\)
has a point above \(t=1\) of odd degree over \(\F_p\).
\end{lemma}
\begin{proof}
Index the radicands by \(j\in\{0\}\cup I\), with
\(h_0(t)=t\), and write the orders as \(d_j p^{b_j}\)
with \(p\nmid d_j\). First take just \(v_j^{d_j}=h_j(t)\).
Over \(\Z_{(p)}\) these equations give a smooth affine
model with geometrically integral special fibre by the
simple-zero argument. In particular there is a single
vertical divisor and \(p\) is a uniformizer there.
Let \(K\) be the completion of its function field for
this valuation, with residue field \(k\), the function
field of the smooth special fibre.

Each \(\bar v_j\) on this fibre has a simple zero at
which all the other \(\bar v_l\) are units. Indeed at
a zero of \(\bar h_j\) all other equations are unramified
and \(\bar v_j\) is a parameter. Hence no product
\(\prod_j\bar v_j^{a_j}\), with \(0\le a_j<p\) and
some \(a_j\ne0\), is a \(p\)-th power in \(k\).

Put \(b=\max b_j\). If \(b>0\), adjoin first to \(K\)
the \(p^b\)-th roots of unity. The resulting field \(K'\)
still has residue field \(k\), since
\(\Phi_{p^b}(1+X)\) is Eisenstein at \(p\).
Now take \(w_j^{p^{b_j}}=v_j\). Their splitting field
over \(K'\) has Galois group inside
\(\prod_{b_j>0}\mu_{p^{b_j}}\) via the ratios
\(\sigma(w_j)/w_j\). Were the subgroup proper, the
nontrivial finite abelian \(p\)-group quotient would
have a character of order \(p\). Pulling it back gives
exponents \(0\le a_j<p\), not all zero, for which
\[
                 \prod_{b_j>0} w_j^{a_j p^{b_j-1}}\in K'.
\]
This unit has \(p\)-th power \(\prod_{b_j>0} v_j^{a_j}\).
Reduction contradicts the simple-zero calculation. The
degree is therefore the full product \(p^{\sum b_j}\),
also over \(K\) before the cyclotomic extension, since
extension of the base cannot increase this degree.
For \(b=0\) the degree statement is immediate.

Thus completion at the original vertical divisor leaves
a field of full degree. This gives a single extension of the
valuation, with residue degree a power of \(p\) by
\cite{DVR45}. Every height-one prime above \(p\) contracts
to the generic prime of the special fibre by going down
over the normal base. This proves uniqueness.

On the first special fibre take \(\bar v_0=1\) over
\(t=1\). The other radicands there are \(5/(r_i s_i)\).
Their \(d_i\)-th roots can be taken in an odd-degree
extension of \(\F_p\), using~\eqref{eq:square46} for
the powers of two and odd-degree factors for the rest.
Thus we have a closed point of odd degree. The final
residue field extension over \(k\) has odd degree.
On normalizing, at least one point above the chosen point
has odd relative residue degree. Indeed the sum of the
local ramification indices times the residue degrees is
the field degree, by finiteness of normalization for
curves over finite fields and freeness over the local
discrete valuation ring. This argument also covers
inseparable residue extensions.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:many46}]
Work at a finite level with a finite set of denominators
\(t-p'\), \(p'\in J\subseteq\mathcal P\). If \(J\) is
nonempty, choose \(p=\max J\). In the notation of
Lemma~\ref{lem:manyvertical46} localize \(B\) at these
denominators. The single vertical divisor remains, as
does the point above \(1\) on its normalization, since
\(p'\not\equiv1\bmod p\). We use the integral closure
\(B\), allowing a nonreduced fibre \(B/pB\). Reduction
at the vertical valuation uses \(B/\mathfrak p\).

We give the details of the substitution into the descent
in Theorem~\ref{th:radical45}. The transformed coordinates
still satisfy \(U_i=A_0+A_0^2 h\) for some \(h\) in the
localized generic fibre, where \(A_0=(t-1)(t-4)\).
This also holds after a Vieta move. A vertically integral
\(U_i\) has vertically integral \(h\), since \(A_0\)
is a unit at the generic point of the special fibre.
The height-one criterion in the normal localized model
then gives regularity of \(h\) on that model. Hence
\(\bar U_i=\bar A_0(1+\bar A_0\bar h)\) is a nonzero
function vanishing at the chosen point. A positive
vertical valuation is impossible. In a tie of positive
pole orders the remaining coordinate is integral, and
the monic quadratic for the leading ratio specializes
at this point to \(X^2+1=0\). This is impossible in an
odd-degree extension of \(\F_p\). The same unique-maximum
moves and reversal as in Theorem~\ref{th:radical45}
give vertical integrality.

Above \(t=p\), Lemma~\ref{lem:horizontal46} supplies just
one horizontal divisor. In a tie the remaining coordinate
is regular there, hence belongs to the normal model
with just the other denominators inverted. Its value at
the point is integral above \(p\), since \(B\) is integral
over \(\Z_{(p)}[t]\) and each \(p-p'\) for \(p'\ne p\)
is a unit. As \(K(p)\ne0\) and \(K(p)\equiv0\bmod p\),
the leading quadratic again reduces to \(X^2+1=0\)
in an odd-degree residue field. This excludes ties.
Descent and reversal remove this pole, including for
the original coordinates by the same inverse formulas.
Repeat for the remaining primes. The single point at
infinity in Lemma~\ref{lem:horizontal46} now gives
descent to \(\Z[t]\) by the degree argument used in
Theorem~\ref{th:radical45}. Its converse, density and
smoothness are unchanged.

For the two effective choices in the statement, compute
at common finite levels and clear denominators. The
free basis of rank \(D\) gives a decision procedure
for equality, as in Corollary~\ref{cor:tower45}.
\end{proof}

\begin{example}\label{ex:many46}
Take \(p=11\) and \((r_1,s_1)=(37,53)\). The product
is \(3\bmod11\), so \(h_1(11)\) and \(h_1(1)\) reduce
to \(4\) and \(9\). One can use \(n=m_1=22\), giving
degree \(484\), of which \(121\) comes from the two
eleventh roots. In contrast, for \(p=3\) and
\((r_1,s_1)=(13,37)\), one has \(h_1(1)\equiv2\bmod3\).
An even order would prevent an odd-degree point over
\(1\). This explains the role of~\eqref{eq:square46}
in this proof.
\end{example}

The extra functions cannot all be obtained inside the
two earlier towers over \(\Q(t)\). Every finite level
of those towers is unramified at the primitive \(5^i\)-th
roots of unity. A root of \(h_i(t)\) of any order greater
than one ramifies there. Conversely the former linear
radical ramifies at \(65/17\), absent here. This comparison
is over the named base field. No assertion about abstract
embeddings is needed.

\begin{corollary}\label{cor:both46}
There are computable choices with all orders and infinitely
many allowed poles for which the same conclusion holds
even on adjoining \((1-17t/65)^{1/m}\) for every positive
integer \(m\) to~\eqref{eq:many46}. In particular this gives
a strict enlargement of~\eqref{eq:ring45} for the resulting
\(\mathcal P\) and \(L=\Q\).
\end{corollary}
\begin{proof}
In the recursive construction take new auxiliary primes
larger than \(17\) and all earlier \(|65-17p|\), retaining
their congruences. Choose each new \(p\) larger than these
primes, congruent to \(-1\bmod60\) and \(1\bmod13\)
and \(1\) modulo every auxiliary prime chosen so far.
These conditions are compatible and prime to the modulus.
Again \(5,r_i s_i\) are squares at every pole prime.
Also \(3,13\) are squares there by quadratic reciprocity.
Thus \(48/65\), the additional radicand at \(1\), is
a nonzero square modulo \(p\). At \(t=p\) that radicand
is \(1\bmod p\).

For the proof of Lemma~\ref{lem:degree46} include the
additional radical first, after the optional initial one.
Its leading constant \(-17/65\) has valuation \(-1\)
at \(5\), and its value \(1-17p/65\) gives full degree
after the initial radical by Lemma~\ref{lem:places45}.
Both numbers are units at every \(r_i,s_i\). For the
second number this follows by the size condition for
earlier \(p\) and \(65-17p\equiv48\) for later \(p\).
Thus the induction for the remaining radicals is unchanged.
In the Laurent expansion at infinity include the new
leading constant with exponent of \(u\) equal to
\(-N/m\) for the radical of order \(m\).

The extra simple zero \(65/17\) is nonzero in \(\F_p\)
and cannot be a primitive \(5^i\)-th root since
\(5\nmid p-1\). In characteristic zero it is disjoint
from these roots as well. Thus all the simple zeros
used in Lemma~\ref{lem:manyvertical46} remain available,
including one for the new root. The same proof of the
descent now applies. Strictness follows from ramification
at a primitive fifth root, as above.
\end{proof}

\section*{Acknowledgements}
The author thanks the contributors to the Goldbach Open Conjecture Platform
and the Zhihu AI4S Community. On a personal note, the author is grateful
to Sowon, Yerin, Eunha, Yuju, SinB and Umji of GFRIEND for eleven years
of companionship through their music.

\begingroup\small
\begin{thebibliography}{99}
\bibitem{DVR45} The Stacks Project Authors.
\href{https://stacks.math.columbia.edu/tag/0EXQ}{Extensions of discrete valuation rings}.
The Stacks Project, Section 15.113, Remark 15.113.6.
\bibitem{Normality45} The Stacks Project Authors.
\href{https://stacks.math.columbia.edu/tag/031S}{Serre's criterion for normality}.
The Stacks Project, Tag 031S.
\bibitem{Diff44} The Stacks Project Authors.
\href{https://stacks.math.columbia.edu/tag/0C1B}{Riemann--Hurwitz}.
The Stacks Project, Tag 0C1B.
\bibitem{Spread44} The Stacks Project Authors.
\href{https://stacks.math.columbia.edu/tag/01ZM}{Descending relative objects}.
The Stacks Project, Tag 01ZM.
\bibitem{Irr44} The Stacks Project Authors.
\href{https://stacks.math.columbia.edu/tag/0559}{Irreducible components of fibres}.
The Stacks Project, Tag 0559.
\bibitem{TZ} J. Thorner and A. Zaman.
\href{https://arxiv.org/abs/1803.02823}{A unified and improved Chebotarev density theorem}.
\emph{Algebra Number Theory} \textbf{13} (2019), 1039--1068.

\bibitem{DPR} M. Davis, H. Putnam and J. Robinson.
\href{https://doi.org/10.2307/1970289}{The decision problem for exponential Diophantine equations}.
\emph{Ann. of Math.} (2) \textbf{74} (1961), 425--436.
\bibitem{Mat} Yu. V. Matiyasevich.
\href{https://doi.org/10.1070/IM1971v005n01ABEH001004}{Diophantine representation of enumerable predicates}.
\emph{Math. USSR-Izv.} \textbf{5} (1971), 1--28.
\bibitem{DenefPoly} J. Denef.
\href{https://doi.org/10.2307/1997746}{The Diophantine problem for polynomial rings and fields of rational functions}.
\emph{Trans. Amer. Math. Soc.} \textbf{242} (1978), 391--399.
\bibitem{MS27} L. Moret-Bailly and A. Shlapentokh.
\href{https://doi.org/10.5802/aif.2484}{Diophantine undecidability of holomorphy rings of function fields of characteristic 0}.
\emph{Ann. Inst. Fourier} \textbf{59} (2009), 2103--2118.
\bibitem{KP22} P. Koymans and C. Pagano.
\href{https://arxiv.org/abs/2412.01768}{Hilbert's tenth problem via additive combinatorics}.
arXiv:2412.01768, Theorems 1.1 and 1.2.
\bibitem{SX} Z.-W. Sun and J. Xie.
\href{https://hexagonmath.org/pdf/2612.00568v1}{On Hilbert's tenth problem with 4 or 5 unknowns}.
Hexagon preprint 2612.00568v1, 6 December 2026.
\bibitem{RR27} The Stacks Project Authors.
\href{https://stacks.math.columbia.edu/tag/0B5B}{Riemann--Roch}.
The Stacks Project, Tag 0B5B.
\bibitem{Normal43} The Stacks Project Authors.
\href{https://stacks.math.columbia.edu/tag/0AVB}{Reflexive modules}.
The Stacks Project, Tag 0AVB, applied to the ring as a module over itself.
\bibitem{ZC26} T. Zhu.
\href{https://doi.org/10.5281/zenodo.25550372}{Cubic surfaces, polynomial solutions and integer points}.
Zenodo preprint, version 1.0.0, 23 December 2026.
\end{thebibliography}
\endgroup
\end{document}